\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,array,booktabs}
\usepackage[textwidth=139mm,textheight=211mm,centering,headheight=17pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{24,48,73}
\definecolor{pine}{RGB}{0,91,85}
\hypersetup{pdftitle={Closedness of planar images of a fixed linear rank cone},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Computability and convex geometry of linear rank cones},
colorlinks=true,citecolor=pine,linkcolor=ink,urlcolor=pine,bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\cR}{\mathcal R}
\newcommand{\cP}{\mathcal P}

\newcommand{\trans}{^{\mathsf T}}
\newcommand{\sig}{\Sigma^0_3}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\COF}{COF}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\re}{Re}

\newcommand{\av}{\mathbb E}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries\color{ink}Closedness of planar images\\ of a fixed linear rank cone\par}
\end{center}
\begin{abstract}
For one fixed closed linear rank cone in characteristic zero, deciding whether its image under two integer rows is closed is $\sig$-complete. One row can be fixed and the other affine in a single natural number. At input $e$ the closure is always the wedge $x\geq 0$, $y\leq (1+e^2)x$. The only uncertainty is whether the upper boundary ray is present. The same conclusion holds for the cone of ranks of idempotent packings of a fixed subcubic graph of any prescribed minimum girth. In both settings the bound is exact even for membership of a specified rational point.

The lower bounds use the marked-presentation theorem of Fu, Yu, Zhang and Zhao as a preprint input. We derive the needed qualitative multiplication tests directly from their Proposition~5, using ideas of Bachner and Grenfell. No repetition parameter or uniform rank gap enters the reduction. An explicit subspace construction gives the linear rank result independently of graph encoding. For every closed convex cone with a computable dense sequence we give a planar upper bound, which also applies to almost-entropic vectors. The matching lower bound here is confined to characteristic-zero ranks and the indicated packing cones.
\end{abstract}

\section{The boundary ray}\label{intro}

A linear map of a closed convex cone can lose a ray. For instance, project the cone of positive semidefinite matrices
\[
 \begin{pmatrix}x&y\\ y&z\end{pmatrix}
\]
onto $(x,y)$. For $x>0$ one may take $z=y^2/x$. At $x=0$ only $y=0$ is possible. Approaching $(0,1)$ forces every lift to escape bounded sets. Our problem is to decide whether such escape is necessary when the source cone is fixed and the linear map is given exactly.

\subsection{Two fixed sources}

Write $\N=\{0,1,\ldots\}$. For a field $K$ let $\cR_n(K)$ be the closed conic hull of
\begin{equation}\label{rankdef}
 r(S)=\dim_K\sum_{j\in S}U_j,\qquad
 \varnothing\ne S\subseteq [n],
\end{equation}
as the $U_j$ range through subspaces of a common finite-dimensional space. Put $r(\varnothing)=0$. The closed conic hull includes the origin. The ambient vector space of the cone is real even when $K$ is countable.

For a finite simple graph $G$, an idempotent packing over $K$ assigns to each vertex $v$ an endomorphism $P_v$ of a common space of dimension $d>0$ such that
\[
 P_v^2=P_v,\qquad P_vP_w=P_wP_v=0\quad(vw\in E(G)).
\]
Write $\cP_G(K)$ for the closed conic hull of $(d,(\rk P_v)_v)$. There is no requirement of self-adjointness. This distinction matters in the passage from polynomial matrices to packings.

In either case we first close the source and then take the actual image. All assertions about decision problems concern finite descriptions of the rows. No decision procedure or representation of the coefficient field is part of the input.

\begin{thm}[An affine pencil]\label{main}
Assume the marked-presentation theorem of Fu, Yu, Zhang and Zhao \cite[Proposition 5]{Fu}, stated in Section~\ref{tables}. For the graph assertion also use the event theorem \cite[Theorem 9.1]{Ganz}. Fix an acceptable numbering $(W_e)_{e\in\N}$ of the computably enumerable subsets of $\N$. Put
\[
 \COF=\{e\mid\N\setminus W_e\text{ is finite}\}.
\]
There are a positive integer $n$ and three integer linear forms $X,Y,Z$ on the space in \eqref{rankdef} such that the following holds over every characteristic-zero field. The image of $\cR_n(K)$ under
\begin{equation}\label{pencil}
 L_e=(X,Y+eZ)
\end{equation}
is precisely
\[
 \{(0,y):y\leq 0\}\ \cup\
 \{(x,y): x>0,\ y<(1+e^2)x\},
\]
together with the missing ray $\{(x,(1+e^2)x):x>0\}$ exactly when $e\in\COF$.

For each prescribed integer $g\geq 3$ the same statement holds with a fixed graph $G$ and three integer forms on $\cP_G(K)$. The graph has maximum degree at most three, degeneracy at most two and girth at least $g$.
\end{thm}

Degeneracy at most two means that every nonempty subgraph has a vertex of degree at most two. The two triples of forms need not coincide. An integer scalar common to both rows does not change a conic image.

\begin{cor}\label{complex}
Under the corresponding inputs, for either fixed source of Theorem~\ref{main}, closedness under two integer rows is $\sig$-complete for computable many-one reductions. Membership of a specified rational vector in the image is also $\sig$-complete. For closedness, completeness holds already for \eqref{pencil}. For membership one may use \eqref{pencil} and the point $(1,1+e^2)$, or the fixed point $(1,1)$ and a quadratic second row.
\end{cor}

Here $\sig$ means definability with three alternating blocks of natural number quantifiers starting with an existential block and a computable predicate. The upper bounds are proved in Section~\ref{upper}. Theorem~\ref{main} supplies the lower bounds. For fixed-point membership replace the second row by $Y+eZ-e^2X$. This shear also gives the same closed wedge at every input if that normalization is preferred.

\subsection{Why the number of rows matters}

Chen \cite[Theorems 4, 6 and 7]{Chen} establishes a universality theorem for finite conic hulls, a coanalytic-complete closedness test with three rows and a compact section theorem. His two-row argument places the problem in the arithmetical hierarchy and asks for the precise level. Theorem~\ref{main} and Corollary~\ref{complex} determine it for characteristic-zero ranks. A cone in the line is always closed. Thus even for a single fixed number of subspaces the change from one to two rows is substantial. Appending unused subspaces with value zero and restricting back to the chosen coordinates shows that the result persists for every larger number of subspaces.

Our construction uses two more features than the encoding of a list of directions. A limiting direction has a positive amount of mass available only if a sequence of tests eventually succeeds. Also, an arbitrary assignment must obey the supporting inequality with an error controlled by a \emph{fixed} linear combination of ranks. The first feature controls attainment. The second prevents unintended points from entering the image when auxiliary equations are removed.

The linear rank region is studied through inequalities as well as representations. See, for example, Ingleton \cite{Ing}, Dougherty, Freiling and Zeger \cite{DFZ}, K\"uhne and Yashfe \cite{KY} and Sun \cite{Sun}. Work on entropy and undecidability includes Li \cite{Li,Li2} and Yashfe \cite{Yashfe}. The classical distinction between a linear image and its closure in convex optimization is discussed by Rockafellar \cite{Rock} and Pataki \cite{Pataki}. A rational description of the closure in our examples will be available before solving any of the tests.

\subsection{Inputs and division of the proof}

The only computational hardness input beyond elementary recursion theory used in the linear rank construction is the preprint of Fu, Yu, Zhang and Zhao \cite[Proposition 5]{Fu}. We use its assertion about a marked generator in a finite presentation. We give an independent deduction of the finite table property used below. This deduction is patterned on the link argument of Bachner \cite{Bachner} and its adaptation by Grenfell \cite[Section 2]{Grenfell}. In particular, no part of the proof depends on a choice of a number of repetitions in a nonlocal game. We specify the external statement precisely in Section~\ref{tables}. The lower bounds rely on that statement. The upper bounds do not.

Grenfell's construction \cite[Sections 3--5]{Grenfell} of a sequence of computations in a single rank problem supplies the architecture of the simulation. We give the equations and the arguments needed here, with an additional index and a different output mechanism. There is no summation of simulation errors over the computations. Only simple rank comparisons are used in the uniform part of the proof.

For subspaces we give a direct construction with three coordinate spaces. For the separate graph assertion we use the algebraic event encoding of Ganz \cite[Theorem 9.1]{Ganz}, explicitly distinguishing its universal-algebra conclusion from its assertion about finite matrices. A graph of bounded degree will suffice because we can penalize selected edges by linear forms.

\tableofcontents

\section{Bounded lifts and the upper bound}\label{upper}

\subsection{The effective convention}
A computable dense sequence in a closed cone $C\subseteq\R^a$ is a sequence of points of $C$ approximable in each coordinate to error $2^{-k}$ by a single algorithm on the index and $k$, with dense range. In the examples we obtain rational points. It is enough to have a computable enumeration with possible repetitions, since a zero can be output at each stage with no new event.

\begin{lem}\label{dense}
Both rank cones defined above have computable dense sequences of rational points, uniformly in the number of subspaces or the graph. Each cone is the same over every field of characteristic zero.
\end{lem}
\begin{proof}
To describe an arrangement write each subspace as a column space. Each coordinate is a rank of a juxtaposition of column matrices. Prescribing rank $s$ means vanishing of the $(s+1)$-minors and nonvanishing of a chosen $s$-minor when $s>0$. Empty or oversized minors cause no condition beyond the corresponding dimension bound. For a given realization we can choose a witness for each nonvanishing condition. For a packing, add the polynomial equations for idempotence and the two edge products.

All coefficients are rational. A system realized in a field of characteristic zero generates a proper ideal after inverse variables have been introduced for the nonzero minors. The weak Nullstellensatz, or Zariski's lemma applied to a maximal ideal of this finitely generated rational algebra, gives a solution over a finite extension of $\Q$ \cite{AM}. Restricting scalars to $\Q$ multiplies every dimension and every rank by the extension degree. A rational solution remains a solution over any characteristic-zero field by extension of scalars. This proves equality after conic combinations and closure.

Enumeration of rational matrices, exact rank tests and all rational conic combinations now suffice. For arrangements it is harmless to include redundant columns and a larger ambient space. For packings the common dimension must be enumerated along with the idempotents.
\end{proof}

\begin{prop}[Bounded lifting]\label{bound}
Let $C$ be a closed convex cone in a finite-dimensional real vector space with a computable dense sequence $w_j$. For rational maps $L$ into the plane the assertion that $LC$ is closed is $\sig$, uniformly given that sequence. In any fixed output dimension membership of a rational point in $LC$ is $\sig$.
\end{prop}
\begin{proof}
For membership of $v$ use
\begin{equation}\label{pointtest}
 \exists M\in\N\quad\forall k\geq1\quad\exists l\quad
 \|w_l\|_\infty<M,\quad \|Lw_l-v\|_\infty<1/k .
\end{equation}
A lift permits slack in $M$. Conversely the bounded witnesses have a convergent subsequence whose limit lies in $C$. Strict comparisons are semidecidable, so the last block can include the time for their verification.

For closedness, enumerate the nonzero $Lw_j$ by strict positivity of their norms. For each such index put $u_j=Lw_j/\|Lw_j\|_\infty$. Use the test
\begin{equation}\label{unittest}
 \exists M\quad\forall j,k\geq 1\quad\exists l\quad
 \|w_l\|_\infty<M,\quad \|Lw_l-u_j\|_\infty<1/k
\end{equation}
on the enumerated indices, numbering the dense sequence from one. Formally the universal block also supplies a stage. If $j$ has not appeared by that stage the condition is vacuous. This avoids deciding whether a computable real is zero.

If \eqref{unittest} holds, the compact set
$L(C\cap[-M,M]^a)$ contains every enumerated direction and thus all their limits. Every nonzero point of $\overline{LC}$ is a positive multiple of one such limit. This proves closedness, including the case of an empty list of directions.

In the other direction a closed planar convex cone is generated by finitely many vectors. For a proper full-dimensional cone use the endpoints of the arc on the unit circle, adding an interior direction for a half-plane. For a line or plane include opposite basis vectors. A ray and the zero cone are immediate. Choose one lift of each generator. A unit direction can be expressed as a nonnegative combination of an independent subset of generators by eliminating linear dependences. Each of the finitely many independent subsets admits a bounded inverse on its span. The coefficients, and therefore the norms of these lifts, are uniformly bounded. Increasing the bound by one and approximating the lifts proves \eqref{unittest}.
\end{proof}

The argument also works with a promised polyhedral closure in any output dimension. Without that promise the forward implication from closedness to bounded lifting used the geometry of the plane. Finite-dimensionality of the source by itself would not justify choosing finitely many generators in higher output dimensions.

For the almost-entropic cone the entropies of rational finite laws are uniformly computable. Their rational conic combinations give a computable dense sequence by continuity on each finite probability simplex, with $0\log 0=0$. Thus Proposition~\ref{bound} gives the $\sig$ upper bound there too. The arguments below require matrix operations and will not give a corresponding entropy lower bound.

\subsection{An index set with three blocks}

For completeness we include the reduction to cofiniteness, in the usual numbering convention of Rogers \cite{Rogers} and Soare \cite{Soare}. An acceptable numbering permits uniform compilation of a parameter into a program index. We may take $W_e$ to be the domain of partial computable function $e$.

\begin{lem}\label{cof}
$\COF$ is $\sig$-complete.
\end{lem}
\begin{proof}
Membership is the assertion that there is a bound beyond which each number enters $W_e$ at some stage. For hardness, let the given predicate on $b$ be
\[
 \exists a\ \forall k\ \exists s\ R(b,a,k,s)
\]
with $R$ computable. At stage $t$ compute for $a\leq t$ the largest $l\leq t$ for which every $k<l$ has a witness $s\leq t$. For each $a$ this length is nondecreasing after introduction and increases infinitely often just when $a$ works.

Maintain one distinct marker for each introduced index $j$. At an increase for $a$, enumerate the present locations of markers $j\geq a$ and replace those markers by fresh numbers. At each stage introduce the next marker and enumerate all unmarked numbers up to the stage. Fresh locations are taken above the stage and above every previously used number. Use any fixed order within a stage.

If $a$ works, every marker with index at least $a$ is moved infinitely often. At most $a$ locations can remain outside the enumerated set. If none works, each fixed marker is moved only finitely often, since it responds to finitely many indices. The final locations form an infinite complement. This is a uniform enumeration procedure in $b$.
\end{proof}

\section{A qualitative table test}\label{tables}

This section reduces the input from group theory to a finite question about multiplication of complex matrices. The quantifiers on errors are decisive. We will use a lower bound for one finite table at a time. It may depend arbitrarily on the table and need never be computed.

\subsection{The external statement}

For complex matrices of order $d>0$ let
\[
 \tau(A)=d^{-1}\Tr(A),\qquad
 \|A\|_2^2=\tau(A^*A),\qquad \rho(A)=d^{-1}\rk A.
\]
The subscript 2 always denotes the normalized Hilbert--Schmidt norm in this part of the paper. A word on group generators is evaluated using true inverses.

\begin{quote}
\textbf{Marked-presentation input} \cite[Proposition 5, p.~19]{Fu}.
From a machine and an input one can effectively produce a finite group presentation with a distinguished generator $W$. On a halting input some finite quotient has $W\ne 1$. On a nonhalting input there is no sequence of finite-dimensional unitary tuples for which all relators tend to the identity in $\|\cdot\|_2$ and $\|U_W-I\|_2\geq 1/2$ throughout.
\end{quote}

More precisely, the cited proposition bounds below a weighted mean of squared errors by a positive constant under the indicated separation. For any fixed presentation the maximum dominates the mean. We do not need the bound on relator length, the complexity of producing the presentation or uniformity of the constant. We take this result as an external theorem. In particular, the recovery of finite algebra witnesses in \cite[Section 3.6]{Fu} is outside our proof.

A table with labels $0,\ldots,m$ is a finite list of triples $(a,b,c)$. The matrices $D_a$ are required to be invertible of one common positive order and to satisfy $D_0=I$, $D_1=-I$. Its error is
\[
 \max_{(a,b,c)}\rho(D_aD_b-D_c).
\]
The table need not be a full multiplication table of a group.

\begin{thm}[Table property]\label{tp}
Assume the marked-presentation input. There is a total algorithm assigning to each pair $(i,n)$ a table such that
\begin{enumerate}
\item if $n\in W_i$, the table has an exact complex solution in some positive dimension,
\item if $n\notin W_i$, the infimum of its errors over all dimensions and all allowed complex assignments is positive.
\end{enumerate}
\end{thm}

Grenfell \cite[Proposition 2]{Grenfell} gives a stronger numerical gap via the binary linear-system game of \cite[Theorem 1]{Fu}. Our route uses a different presentation before applying the same geometric ideas. We introduce two auxiliary permutations and encode their commutator with a mark. This lets us use \cite[Proposition 5]{Fu} directly. We include proofs of the finite spectral and matrix steps to make clear exactly what is needed of the external result.

\subsection{Producing a sign from an arbitrary mark}

Apply the input to the computation that halts when $n$ appears in $W_i$. Let $\mathcal G$ be the generators of its presentation. Adjoin symbols $u,a$. For each $s\in\mathcal G\cup\{u\}$ introduce two letters $s',s''$ and write $\widehat s=s's''$. The list $\mathcal B$ of letters consists of these factors and $a$. Require all letters in $\mathcal B$ to square to one. Rewrite each old relator using the hats. Add the words
\begin{equation}\label{marker}
 C=[\widehat W,\widehat u],\qquad C^2=1,\qquad
 aCa^{-1}C^{-1}=z,\qquad [S,T]=STS^{-1}T^{-1}.
\end{equation}
Here $C$ abbreviates a word and $z$ will have prescribed matrix $-I$. The symbol $a$ alone, among the letters of $\mathcal B$, will require no control of its singular values, and it is kept outside the auxiliary group below.

\begin{lem}[The mark]\label{mark}
In the halting case there is a finite permutation group realizing all relations on the paired letters, including $C^2=1$, with $C\ne 1$. In any unitary tuples satisfying the relations on all letters with $z=-I$ up to errors tending to zero in $\|\cdot\|_2$, one has
\[
 \liminf\|\widehat W-I\|_2\ \geq\ 1/\sqrt{2}.
\]
\end{lem}
\begin{proof}
Let $H$ be the finite quotient and let its elements act by left translation on $H\times\{0,1\}$. Take $\widehat u$ to transpose the two points over $1_H$. Its conjugate by $\widehat W$ transposes the two points over the image of $W$. These transpositions have disjoint supports, so $C$ is a nonidentity involution. Every permutation is a product of two involutions, since on each cycle indexed by $\Z/l\Z$ the maps $x\mapsto 1-x$ and $x\mapsto -x$ compose to the cyclic shift. Apply this separately to every generator and to $\widehat u$.

For the second assertion multiply the last approximate relation in \eqref{marker} by the unitary $C$ on the right. Cyclicity and $|\tau(T)|\leq\|T\|_2$ imply $2|\tau(C)|\to0$. Therefore
\[
 \|C-I\|_2^2=2-2\re\tau(C)\longrightarrow 2.
\]
Replacing both occurrences of $\widehat W$ in the commutator by identity costs at most $2\|\widehat W-I\|_2$. This proves the estimate, with room above $1/2$.
\end{proof}

Using the mark itself as a fixed negative scalar would impose a relation not supplied by an arbitrary finite quotient. The two layers and the disjoint transpositions avoid any requirement on its order. The additional passage to a regular representation below makes the two eigenspaces of the new involution have the same dimension.

\subsection{A finite set of auxiliary labels}

We describe the finite construction behind the spectral estimate, following Bachner \cite[Lemma 6.3]{Bachner} and Grenfell \cite[Section 2.1]{Grenfell}. Work first over the field $k=\F_{16}$ in the group algebra of the free group on the paired letters $\mathcal B\setminus\{a\}$. The group at this point is free even on letters intended to become involutions. Write $V$ for the $k$-linear span of the identity, the letters and their inverses. Put $D=\langle V V\rangle_k$. Both spaces are finite, with effective coordinates obtained by free reduction.

Use $x_{ij}(v)=I+vE_{ij}$. Let $r$ cyclically permute basis vectors in the order $1,2,3$ and set
\begin{equation}\label{sets}
 P=\langle x_{12}(V),x_{23}(V)\rangle,\quad
 S_+=PrP,\quad S_-=Pr^{-1}P,\quad S=S_+\cup S_-.
\end{equation}
In coordinates $12,23,13$ the group $P$ consists of all triples $(v,w,c)$ in $V\times V\times D$. The multiplication law adds the coordinates and also adds $vw'$ to the last coordinate. The commutators of the first two root groups give all products in the third, and their sums span $D$. The $(3,1)$ entries on $S_+$ and $S_-$ are respectively zero and one. Hence these two sets are disjoint, and disjoint from $P$ as well, the latter assertion for $S_+$ following for instance from $r\notin P$.

Introduce one group label $A_s$ for each element of $P\cup S$, with $A_{1_P}=I$. Use formal inverses, identifying the labels for inverse elements in $S$ through inverse relations. Impose
\begin{align}
 A_s A_t A_v&=I,\quad
 (s,t,v)=(p_1rp_2^{-1},p_2rp_3^{-1},p_3rp_1^{-1}),\label{triangle}\\
 A_p A_s&= A_{ps}\quad(p\in P,\ s\in S),\label{translation}\\
 A_p A_r A_q&= A_{prq}\quad(p,q\in P).\label{double}
\end{align}
All triples of $p_j\in P$ are used in \eqref{triangle}. The product $ps$ in \eqref{translation} and the product $prq$ in \eqref{double} index single labels. The triangle is a true relation in the group algebra because $r^3=I$.

For each $\ell\in\mathcal B\setminus\{a\}$ the matrix $T_\ell$ representing that letter is constrained to equal a fixed word. In writing this word a root element in $P$ means its label and $r$ means $A_r$. Put
\begin{align}
 x_{21}(v)&=[x_{23}(v),r^{-1}x_{12}(1)r],\nonumber\\
 w(b)&=x_{12}(b)x_{21}(-b^{-1})x_{12}(b),\nonumber\\
 T_\ell&=w(\ell)w(-1).\label{word}
\end{align}
Indeed the conjugated element in the first formula is $x_{31}(1)$, and the elementary commutator gives the desired root element. In the group algebra the product in \eqref{word} equals $\diag(\ell,\ell^{-1},1)$. This follows by multiplying the top-left two by two blocks
\[
 \begin{pmatrix}0&b\\-b^{-1}&0\end{pmatrix}
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
In characteristic two the minus signs inside this construction have no effect. The later complex prescription $z=-I$ is imposed in an entirely different representation.

The extra letter $a$ has only the square relation and the last
relation of \eqref{marker}. It will be chosen at the level of complex
matrices. Lemma~\ref{mark} explains the separation for unitaries.
For general matrices we will recover the same lower bound from a
large negative eigenspace, without estimating the norm of $a$.

\begin{lem}[Exact assignments]\label{exacttable}
In the halting case the whole list has an exact assignment by invertible complex matrices.
\end{lem}
\begin{proof}
Evaluate the free letters as the paired involutions of Lemma~\ref{mark} in a finite permutation group $H'$. All the labels of \eqref{sets} now have images in the finite group $\GL_3(k[H'])$. For an involution $b$ the right side of \eqref{word} is $\diag(b,b,1)$. This embeds the products of the paired letters by the same group homomorphism. Consequently the old relators hold, and the image of $C$ is still a nonidentity involution.

Pass to the complex left regular representation of this finite matrix group. Every orbit of $C$ on the basis has size two. Take $a$ diagonal with entries $1,-1$ on each such orbit. Conjugation by $a$ sends $C$ to $-C$. This supplies the last missing relation without changing any other assignment.
\end{proof}

\subsection{A bound for the link}

On vertex set $S$ form a multigraph with the three edges
\[
 \{s,t^{-1}\},\quad\{t,v^{-1}\},\quad\{v,s^{-1}\}
\]
for each indexed triangle of \eqref{triangle}. Indexing counts multiplicity. Let $M$ denote its random walk with the uniform probability inner product.

\begin{lem}\label{link}
The graph is regular. For any function $f$ of mean zero with values in a real Hilbert space,
\[
 \langle f,Mf\rangle\leq \tfrac14\langle f,f\rangle .
\]
\end{lem}
\begin{proof}
It suffices to consider scalar functions by expanding in an orthonormal basis on the finite span of the values. Fix $p_2=p$. The first edge sweeps all edges between $Prp^{-1}$ and $Pr^{-1}p^{-1}$ exactly once, by the independent choices of $p_1,p_3$. The other two edges give the same multiset after cyclic permutation of the indices. Direct inspection of the three strictly upper triangular entries gives
\[
 P\cap r^{-1}Pr=x_{12}(V)=A,\qquad
 P\cap rPr^{-1}=x_{23}(V)=B .
\]
Thus the two sets in the bipartite description are indexed by the left cosets $pA,pB$. Each coset vertex is replaced by $|P|$ copies with identical neighborhoods. The incidence graph joins $pA$ to $pB$ for every $p\in P$. Each side has degree $|V|$, since $A\cap B$ is trivial. The replacement by identical copies adds only zero eigenvalues to its normalized adjacency operator.

In the triple notation for $P$, the two cosets have coordinates
\[
 (w,c)\qquad\text{and}\qquad (v,c-vw).
\]
Fourier expansion in the additive group of $D$ separates the averaging operator into blocks. For the trivial character one gets ordinary averaging between copies of $V$. On the constants of each side the eigenvalues are $1$ and $-1$. On the remaining part of this block the operator vanishes.

For a nontrivial character $\chi$ the matrix from one side to the other has entries $|V|^{-1}\chi(-vw)$, with row $w$ and column $v$. Multiplication by its adjoint gives the matrix with entry $|V|^{-1}$ when $w-w'$ belongs to
\[
 D_\chi=\{b\in V:\chi(vb)=1\text{ for every }v\in V\},
\]
and zero otherwise. This set is a $k$-subspace because scalar multiplication can be moved to $v$. If it were all of $V$, the character would be trivial on products and therefore on their additive span $D$. It follows that the squared norm of the block is $|D_\chi|/|V|\leq 1/16$. The full bipartite operator on the block has upper eigenvalue at most $1/4$. Only the upper bound matters here, since the constant difference across the two sides has eigenvalue $-1$.
\end{proof}

\section{From rank errors to unitary tuples}\label{unitary}

Fix a single list from Section~\ref{tables}. All limits in this section allow the dimension of the assignment to vary. The symbols $o(1)$ refer to a hypothetical sequence of invertible assignments with every normalized rank error tending to zero. The number of generators and the sizes of all words remain fixed. This order of quantifiers lets us dispense with uniform estimates in the transfer back to individual generators.

\subsection{Defects of invertible matrices}

For an invertible complex matrix define
\begin{equation}\label{defD}
 D_A=(A^*A-I)(A^*A+I)^{-1},\qquad
 \ell(A)=\|D_A\|_2 .
\end{equation}
The eigenvalues of $D_A$ are $\tanh(\log s)$ for singular values $s$ of $A$. In particular $D_A$ is a Hermitian contraction, $D_{A^{-1}}=-D_{A^*}$ and $\ell(A^{-1})=\ell(A)$. The resolvent identity gives
\begin{equation}\label{res}
 \rho(D_A-D_B)\leq 2\rho(A-B),\qquad
 \|D_A-D_B\|_2^2\leq 8\rho(A-B).
\end{equation}
Indeed $A^*A-B^*B$ has rank at most twice the rank of $A-B$, and the difference of the two contractions has operator norm at most two. The corresponding assertions for inverses follow by multiplying $B-A$ by $A^{-1}$ on the left and $B^{-1}$ on the right.

\begin{lem}[Triangle inequality for the defect pairing]\label{trianglelem}
For $ABC=I$ one has
\begin{equation}\label{bachineq}
 \tau(D_A D_{B^{-1}})+\tau(D_B D_{C^{-1}})
     +\tau(D_C D_{A^{-1}})
 \ \geq\ \frac{\ell(A)^2+\ell(B)^2+\ell(C)^2}{3}.
\end{equation}
\end{lem}
\begin{proof}
We give the matrix argument of \cite[Lemma 5.2 and Proposition 5.3]{Bachner} in the form needed here. Changing the bases at the three vertices by independent unitaries conjugates both defects in each pairing by the same unitary. Fix the middle basis between $A$ and $B$, and use polar decomposition at the two other vertices to make $A,B$ positive definite. Put
\[
 X=D_A,\quad Y=D_B,\quad K=I+YX,\quad H=(K+K^*)/2.
\]
Both $X,Y$ have operator norm strictly below one. Thus $0<H<2I$ and $K$ is invertible. Set $Z=(X+Y)K^{-1}$. In the indicated order,
\[
 I\pm Z=(I\pm Y)(I\pm X)K^{-1}.
\]
Consequently
\[
 (I+Z)(I-Z)^{-1}=(I+Y)A^2(I-Y)^{-1}
       =S BA^2B S^{-1},\qquad S=(I-Y)B .
\]
Here $(I+Y)=(I-Y)B^2$. Applying the inverse fractional linear change yields $Z=S D_{AB}S^{-1}$. As $S$ commutes with $Y$,
\[
 \tau(YD_{AB})=\tau(YZ)=1-\tau((I-Y^2)K^{-1}).
\]
Exchanging $X,Y$ changes $K$ to $K^*$. Both traces on the left are real, since they pair Hermitian matrices. Factoring $K=H^{1/2}(I+iL)H^{1/2}$ with $L$ Hermitian gives
$\re(K^{-1})\leq H^{-1}$ by $(I+L^2)^{-1}\leq I$, where $\re$ denotes the Hermitian part. It follows that
\begin{align*}
 \tau(YD_{AB})+\tau(XD_{BA})
 &\geq 2-\tau((2I-X^2-Y^2)H^{-1})\\
 &=\tau((X+Y)^2H^{-1})\\
 &\geq \tfrac12\tau((X+Y)^2).
\end{align*}
In the equality use $2H=2I+XY+YX$. The last inequality uses positivity under the trace of a product of positive semidefinite matrices. The cyclic pairing in \eqref{bachineq} subtracts $\tau(XY)$ from the left side because $C=(AB)^{-1}$. This gives at least $(\ell(A)^2+\ell(B)^2)/2$. The same argument with the two other cyclic starting points and averaging gives \eqref{bachineq}.
\end{proof}

\begin{lem}[Products and truncation]\label{polar}
For a fixed number of invertible factors with $\ell(A_j)\to0$, their product has defect tending to zero. Each such factor has a replacement $B_j$ with operator norm at most two and
\[
 \rho(A_j-B_j)=o(1),\qquad \|B_j-U_j\|_2=o(1)
\]
where $U_j$ is the polar unitary of $A_j$. Inverse letters have the same property with $B_j^{-1},U_j^*$.
\end{lem}
\begin{proof}
For every fixed $t>0$ the fraction of singular values outside $[e^{-t},e^t]$ is at most $\ell(A_j)^2/\tanh^2 t$. For a product of $m$ factors intersect the preimages of their good right singular subspaces under the corresponding suffix products. The codimension is $o(d)$ and on this intersection length distortion lies between $e^{-mt}$ and $e^{mt}$. Applying the min--max principle to the two bounds separately gives at most $o(d)$ singular values outside this latter interval. First take a limit superior and then send $t$ to zero. This proves the product assertion.

In the polar decomposition replace singular values outside $[1/2,2]$ by one. This modifies only $o(d)$ directions. On the retained interval the singular values converge in proportion to one and are bounded, so their normalized mean squared deviation tends to zero. The truncated inverse has the reciprocal retained values, with the same properties. The polar unitary of an inverse is the adjoint of the original polar unitary.
\end{proof}

\subsection{Balancing the assignments}

Suppose now that the word relations hold up to $o(1)$ in $\rho$. Replace each inverse label in $S_-$ by the actual inverse of its mate in $S_+$. Their differences have rank $o(d)$ by the inverse relations. Replacing any fixed number of factors at this cost preserves $o(1)$ errors even for products of unbounded matrices. Indeed telescope the product and use the ideal property of rank.

\begin{lem}\label{balance}
By a simultaneous change of basis of all labels we may arrange
\[
 \left\|\av_{s\in S}D_{A_s}\right\|_2=o(1).
\]
\end{lem}
\begin{proof}
Following Bachner \cite[Proposition 5.5]{Bachner}, in each dimension minimize
$\av_{s\in S}\log\det(I+A_s^*A_s)$
on the ordinary closure of the simultaneous conjugacy orbit of the $S$-tuple. A bounded sublevel set bounds each largest singular value because all summands are nonnegative. Each determinant $\det A_s$ stays fixed and nonzero in the closure. Thus a minimum exists and all the matrices there remain invertible.

At the minimum conjugate by $\exp(tH)$ for Hermitian $H$. The derivative of a summand, using $\dot A=HA-AH$, is
\begin{align*}
 2\Tr\big(H[A(I+A^*A)^{-1}A^*
                -A^*A(I+A^*A)^{-1}]\big)
   =-\Tr\big(H(D_{A^{-1}}+D_A)\big).
\end{align*}
The closure is invariant under conjugation and inverse symmetry is preserved. Vanishing of the mean derivative for every Hermitian $H$ forces the mean defect matrix to be zero. Approximate the minimizer by a point of the orbit to any positive tolerance, chosen to tend to zero along the sequence. Conjugate every remaining label by the same change of basis. Only actual changes of basis are used on the full tuple, so all word ranks are unchanged.
\end{proof}

\begin{prop}\label{uniprop}
In these bases every paired letter has $\ell(T_\ell)\to0$.
\end{prop}
\begin{proof}
Put $f(s)=D_{A_s}$ and $E=\av_s\ell(A_s)^2$. For each triangle in \eqref{triangle} replace its last matrix by $(A_s A_t)^{-1}$. This changes the last factor by normalized rank $o(1)$. By \eqref{res}, Cauchy--Schwarz and boundedness of the defects, \eqref{bachineq} holds for the original triangle with an additive $o(1)$ error. The same statement holds for its inverse terms.

The distribution of each of $s,t,v$ is uniform on $S_+$, since a double coset is a transitive orbit of $P\times P$ with equal fiber sizes. Inversion preserves $\ell$, so the mean squared defect on this half is $E$. The normalized adjacency pairing is the average of the three edge pairings per triangle. Dividing \eqref{bachineq} by three and averaging therefore gives
\[
 E/3-o(1)\leq \langle f,Mf\rangle
 \leq E/4+o(1).
\]
The last inequality applies Lemma~\ref{link} after subtracting the mean from Lemma~\ref{balance}. Thus $E\to0$. With the presentation fixed, $S$ is a fixed finite set and each individual defect tends to zero.

For $p\in P$ choose any $s\in S$. Then $A_p$ differs from $A_{ps}A_s^{-1}$ by normalized rank $o(1)$. Lemma~\ref{polar} and \eqref{res} give $\ell(A_p)\to0$. Since $r\in S$, all factors in \eqref{word} now have the same property. The product assertion and \eqref{res} prove the claim.
\end{proof}

\subsection{The marked generator survives}

We establish soundness without applying a polar replacement to the extra letter $a$. A large eigenspace of a nearby matrix is enough. This step addresses a potential hazard of the change of basis. The extra letter may have very large operator norm.

\begin{lem}\label{large}
Suppose that invertible matrices $C,A$ satisfy
\[
 \rho(C^2-I)=o(1),\qquad \rho(ACA^{-1}+C)=o(1).
\]
Then $C$ agrees with $-I$ on a space of dimension at least $(1/2-o(1))d$.
\end{lem}
\begin{proof}
On $\ker(C^2-I)$, an invariant subspace of codimension $o(d)$, retain $C$. Extend by the identity on a complement, giving an involution $C'$ with $\rho(C'-C)=o(1)$. It still satisfies the second estimate. The ranks of $AC'A^{-1}-I$ and $-C'-I$ therefore differ by $o(d)$. They are the multiplicities of the negative and positive eigenvalues of $C'$ respectively. Their sum is $d$. Intersect the negative space with $\ker(C-C')$ to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tp}]
All the listed word relations are effective. To convert them to triples assign a label to each generator, its inverse and every needed prefix of a word. Require both inverse products to equal label zero, the identity. For a relation of two words one may multiply by the inverse of the second word and end at the identity label. Use label one for $z=-I$. Single-letter tests use multiplication by identity. Exact assignments extend by evaluating prefixes. Conversely for any sequence of assignments with errors tending to zero, formal inverses can be replaced by actual inverses at normalized rank cost $o(1)$. Telescoping the prefix equations then gives all word relations with the same qualitative error. This uses only finitely many occurrences for each fixed input. Lemma~\ref{exacttable} proves completeness.

Suppose a nonhalting input admits such a sequence. Balance it as above. For the paired letters use the truncated matrices of Lemma~\ref{polar} and their polar unitaries. Each old relator evaluated on the truncated matrices differs from identity by rank $o(d)$ and has bounded norm, with a bound depending only on its length. It therefore tends to identity in $\|\cdot\|_2$. The difference between each truncated word and the corresponding unitary word tends to zero in that norm by telescoping bounded products. Thus the products of each pair of polar unitaries give a unitary tuple for the old presentation with vanishing relator errors.

Let $C_B,C_U$ denote the commutator in \eqref{marker} evaluated on the truncated and unitary words. Then $\rho(C_B-C)=o(1)$ and $\|C_B-C_U\|_2=o(1)$. The original $C$ satisfies Lemma~\ref{large}, because multiplying its last word relation by $C$ preserves rank errors. Intersect the space from that lemma with $\ker(C_B-C)$. On at least $(1/2-o(1))d$ orthogonal basis directions the matrix $C_B-I$ has length two. Hence
\[
 \liminf\|C_U-I\|_2\geq \sqrt{2}.
\]
The commutator estimate in Lemma~\ref{mark} gives separation of the unitary word for $W$ by at least $1/\sqrt{2}$ in the limit inferior. Discarding finitely many terms gives separation by $1/2$. This contradicts the marked-presentation input.
\end{proof}

\begin{rem}[Which gap is needed]\label{whichgap}
For a fixed table, failure of a positive lower bound is equivalent to existence of a sequence with errors tending to zero. This is why the proof can use the mean-to-individual step for a finite set $S$ of unbounded size across instances. The argument would not give a single numerical error threshold for all the tables. No later estimate uses one.
\end{rem}

\section{Matrix equations and addresses}\label{addresses}

From now on we use only Theorem~\ref{tp}. Any total procedure printing tables with its two properties would suffice. There is no running time requirement.

\subsection{Finite syntax and two kinds of error}

A matrix system is a finite list of equations over the free unital associative algebra over $\Z$ in a finite list of letters. The letters are assigned square complex matrices of a common size $N>0$. The defect $\delta$ is the largest \emph{unnormalized} rank of an equation residual. Equations on fixed block sizes mean the individual equations on entries of blocks.

A map on $U$ lands in $V$ at cost $b$ if composition with the quotient by $V$ has rank at most $b$. Projecting along any complement of $V$ changes the map on $U$ by rank at most $b$. If $V$ is the intersection of kernels of maps, one can add the costs for the individual kernels, since the column of those maps induces an injection of the quotient. No estimate on the norm of any projection is needed.

Replacing a factor of a product at rank cost $b$ changes the product by rank at most $b$. The rank of a block matrix is bounded by the sum of its block ranks. These rules allow telescoping through any fixed list of polynomials. We distinguish carefully between two estimates.
\begin{enumerate}
\item An unindexed $O(\delta)$ will have a constant independent of addresses and input parameters. Such estimates will be iterated in recurrences having summable coefficients.
\item Proofs on a \emph{fixed} grid can depend arbitrarily on the grid. They will be used only in the limit $\delta/N\to0$ with all its coordinates fixed.
\end{enumerate}
The second assertion alone would be inadequate to determine the image of the full cone. We need bounds even at points where none of the auxiliary equations holds.

\subsection{Nine counters}

Use coordinates named
\[
 x_0,y_0,x_1,y_1,x_2,y_2,x_3,y_3,\iota .
\]
For each name introduce a counter $C_j$. Require all counters to commute. For a finite list of affine integer expressions $B$ in the counters, including each counter itself, introduce tests $Z=Z(B)$ and auxiliary matrices $Z'(B)$ with
\begin{equation}\label{zeros}
 Z^2=Z,\qquad BZ=ZB=0,\qquad Z'(B)B=I-Z .
\end{equation}
Require $Z$ to commute with all counters. Products of tests are taken in a chosen fixed order. Complementation replaces a test by its difference from the identity, in the order $I-Z$.

For $a\in\N^9$ set
\[
 V_a=\bigcap_j\ker(C_j-a_jI).
\]
These spaces are defined even if the counter commutations fail. On $V_a$ the expression $B$ is the scalar $B(a)$. If it is zero, $Z'(B)B=I-Z$ makes $Z$ equal to identity there up to rank cost $\delta$. If nonzero, $ZB=0$ makes $Z$ zero to the same accuracy. Here a nonzero integer is invertible in the field. On any such space a fixed product of tests reads the product of the corresponding bits to rank cost $O(\delta)$ by replacing factors from the right.

Write $Z_j=Z(C_j)$. For each $j$ introduce four matrices $D_s,B_s$, $s=1,2$, suppressing $j$ in their names. Put $P=I-Z_j$. Impose
\begin{align}
 B_sD_t&=\mathbf1_{s=t}P,\qquad D_1B_1+D_2B_2=I,\label{counter1}\\
 D_s&=D_sP,\qquad B_s=PB_s,\nonumber\\
 C_kD_s-D_sC_k&=-\mathbf1_{k=j}D_s,\qquad
 C_kB_s-B_sC_k=\mathbf1_{k=j}B_s.\label{counter2}
\end{align}
These are the address relations of \cite[(11)--(12)]{Grenfell} with an additional index for the enumeration parameter.

\begin{lem}[Uniform dimension law]\label{weight}
For each assignment and every $a\in\N^9$,
\[
 \dim V_a=2^{-9-\sum_j a_j}N+O(\delta).
\]
\end{lem}
\begin{proof}
For $J$ a subset of indices and $j\notin J$ put
$U=\bigcap_{k\in J}\ker C_k$ and $U'=U\cap\ker C_j$.
The rank of $P$ on $U'$ is at most $\delta$. On $U\cap\ker P$ the map $C_j$ agrees with $C_jZ_j$ and has rank at most $\delta$. Thus
\[
 |\dim PU-(\dim U-\dim U')|\leq\delta .
\]
The block row $D=(D_1,D_2)$ maps $U\oplus U$ into $U$ at cost $2|J|\delta$ by \eqref{counter2}. Its rank there is at least $2\dim PU-4\delta$ by $BD$ for the block column $B$ of the two $B_s$. The rank is at most $2\dim PU+2\delta$ by $D_s=D_sP$. On $U$ the column $B$ lands in $U\oplus U$ at cost $2|J|\delta$, so $DB=I$ gives
\[
 \dim U\leq 2\dim PU+(3+2|J|)\delta .
\]
In combination these inequalities give $\dim U'=\frac12\dim U+O(\delta)$. Iterating at most nine times gives the all-zero case.

On two copies of $V_{a+e_j}$ the row $D$ lands in $V_a$ at cost at most $18\delta$. Conversely $B$ lands from $V_a$ in two copies of $V_{a+e_j}$ at the same cost. Since $a_j+1\ne0$ the operator $P$ is identity up to rank $\delta$ on each higher copy. The two compositions therefore imply
\[
 |2\dim V_{a+e_j}-\dim V_a|\leq24\delta .
\]
The error in the dimension is halved before the next step. Summation of the geometric series proves uniformity regardless of the order and number of steps.
\end{proof}

\begin{lem}\label{kernel}
For $Z_*$ the product of the nine zero tests on individual counters and for any matrix $T$,
\[
 \rk(TZ_*)=\rk(T|_{V_0})+O(\delta).
\]
Restrictions here have their original ambient codomain.
\end{lem}
\begin{proof}
The product restricts to identity on $V_0$ up to rank $9\delta$. For the opposite bound move each $C_j$ in $C_jZ_*$ through the preceding factors to use $C_jZ_j=0$. The cost per counter is at most $9\delta$, so $Z_*$ lands in the joint kernel at cost at most $81\delta$.
\end{proof}

\subsection{The grids}

At index $i$ and level $h$, both natural numbers, a cell is
$u=(t,b_1,b_2,b_3)\in\{0,\ldots,h\}^4$. Set $u_0=t$ and $u_j=b_j$ for $j>0$. Its address is $x_j=u_j$, $y_j=h-u_j$, $\iota=i$. The base cell has $u=(h,0,0,0)$. Write $D_{i,h}$ for its space. Thus
\begin{equation}\label{dimD}
 \dim D_{i,h}=m_i16^{-h}N+O(\delta),\qquad m_i=2^{-9-i}.
\end{equation}
Each level runs a separate copy of the computation. The base reads the \emph{last} time on that level.

Use the mask
\[
 M=\prod_{j=1}^3 Z(C_{x_j}+C_{y_j}-C_{x_0}-C_{y_0})
\]
for equality of pair sums. Put $s_j=e_{x_j}-e_{y_j}$. For $0\leq j\leq3$ take two shifts $S_j^\pm$ and impose
\begin{align}
 C_k S_j^\pm-S_j^\pm C_k&=\pm(s_j)_k S_j^\pm,\nonumber\\
 S_j^\sigma S_l^\tau&=S_l^\tau S_j^\sigma\quad(j\ne l),\nonumber\\
 S_j^-S_j^+&=I-Z_{y_j},\quad S_j^+S_j^-=I-Z_{x_j},\label{shifts}\\
 S_j^+Z_{y_j}&=0,\quad S_j^-Z_{x_j}=0.\nonumber
\end{align}
An ordinary cell variable $T$ must commute with all counters and satisfy $T=MTM$. The reads of its two neighbors in direction $j$ are
\[
 S_j^- T S_j^+,\qquad S_j^+ T S_j^- .
\]
The first reads the neighbor of larger $u_j$. A masked identity multiplies the residual on the right by a product of tests. Thus at an active address its residual has restricted rank $O(\delta)$. In the computation we use $M$ in addition to any specified condition.

\section{Printing and checking tables}\label{printing}

We explain how a negative instance constrains one rank on the base. The program computes only the table. Whether to realize a nonzero solution will be a choice made by an assignment of matrices.

\subsection{A finite local program}

Choose a deterministic single-head program on the octant $\N^3$ with a finite alphabet of tracks and head states. A static mark at $(i,0,0)$ supplies the parameter. Mark the origin separately. Starting at the origin, the head finds the mark by following the first axis and recording the distance in unary. It then runs the total algorithm of Theorem~\ref{tp} for $(i,0),(i,1),\ldots$ in sequence. A data bit on the three-dimensional grid represents the triples of the current table. At a single tick per table a signal is on at the origin. All ticks are positive and each list is erased before the next one is written.

To justify the spatial convention, universal tape computation can take place on a separate track of the first axis. Store the list there, including a copy for erasure. To write $(a,b,c)$ use a path of successive lengths $a,b,c$ along the three positive directions. Extend one step at a time by returning to the tape, consuming one unary stroke and following the marked path back out. Predecessor and successor arrows and an endpoint marker suffice. Zero lengths are skipped. Write the bit at the endpoint and erase the path on return. The head similarly erases the data bits when the table is no longer needed. Wait if necessary so that every label is at most the tick number. Each $n$ now has a distinct finite tick $h(i,n)$.

The computation gives a synchronous local rule. Each symbol contains the track data and, if present, the head state. The destination reads a move from a neighboring head's old state and data. Boundary information needed before a move can be read at a stationary step. No site without a head changes a persistent track, and a head in transit makes no decision about a wall at its destination until the next update. Preserve the mark as an extra bit. Give arbitrary values to inconsistent neighborhoods to obtain a finite rule.

On $[0,h]^3$ with an exterior symbol for absent neighbors this rule gives the correct history through time $h$. Before the last update the head cannot yet have reached coordinate $h$. In particular a static mark outside the box cannot influence the computation, since only the head reads it. The same observation covers $i>h$. Initialization uses the tests for $x_1=\iota$ and $x_2=x_3=0$ to mark the input.

\subsection{The equations of the local program}

Take a cell variable $L_s$ for each ordinary symbol $s$. At time zero prescribe the initial indicators by Boolean expressions in the spatial origin and input tests, masking the identities by $MZ_{x_0}$. At $t<h$ set the forward time read of $L_s$ equal to the transition polynomial with mask $M(I-Z_{y_0})$.

For each ordinary symbol use the current variable and the six spatial reads. At a neighbor add an exterior indicator equal to identity minus the sum of its ordinary reads. For each neighborhood producing $s$ multiply its seven indicators in a fixed order and then sum these products over those neighborhoods. In the intended computation these are scalar bits on each cell. No commutation of the approximate indicators is presumed. Let $F$ and $O$ be the sums of indicators with data bit one and signal bit one respectively.

Introduce a cell idempotent $E$ commuting with all shifts. For $j=1,2,3$ take cell variables $G_j,H_j$ commuting with both shifts in every direction other than $j$, including time. Impose
\begin{align}
 G_j&=EG_jE,\quad H_j=EH_jE,\quad G_jH_j=H_jG_j=E,\label{localinverses}\\
 G_j&=G_l\quad(x_j=x_l),\qquad G_j=E\quad(x_j=0),\nonumber\\
 G_j&=-E\quad(x_j=1),\qquad
 F(G_1G_2-G_3)=0\quad(y_0=0).\label{localtable}
\end{align}
Here $j,l$ are spatial indices. Parenthetical conditions mean affine zero tests. There are only finitely many equations and variables. None of $i,h,n$ is an index of a distinct equation.

On an exact grid the three families of $G_j$ give three readings of the same table labels. Their common image corner can have dimension zero. A signal is needed because on a partially printed table there is no guarantee that even a list of triples occurring at a positive instance has finished being written.

\subsection{Transport on a fixed grid}

Consider a sequence of ambient sizes $N_l$. For maps between given sequences of spaces write $A\simeq B$ if $\rk(A_l-B_l)/N_l\to0$. This equivalence respects finite sums and compositions. Two spaces of slightly different dimensions can admit maps inverse to each other modulo $\simeq$. We keep the ambient divisor $N_l$ throughout the transport.

\begin{lem}\label{readings}
On a sequence with $\delta_l/N_l\to0$, fix $i,h$. Every cell variable on this grid has readings as endomorphisms of the respective base spaces modulo $\simeq$. Local equations hold on the readings at each cell. Allowed neighbor reads become the readings at the adjacent cells and outward reads vanish. Commutation with a shift gives agreement of readings along its edges. At the base take the restriction followed by projection back to the base.
\end{lem}
\begin{proof}
For each cell choose a projection onto its joint eigenspace. These projections need not be compatible. A cell variable lands back in its own space at cost at most $9\delta_l$ by the counter equations. Along an allowed edge its shift lands in the target at the same cost, since subtracting the target scalar after the shift gives the commutator residual on the source. An outward shift has rank $O(\delta_l)$ there by \eqref{shifts} and the value of the cutoff test.

Project each restricted map onto its target. Replacing a product along any fixed path by its projected factors changes its restriction by $o(N_l)$ in rank, successively from the right. Two opposite edge maps are mutual inverses modulo $\simeq$ by \eqref{shifts}. Each elementary square in distinct directions commutes modulo $\simeq$ by the same equations.

Transport from the base by any shortest path, using backward time and positive spatial steps. Two such paths differ by adjacent swaps of steps in distinct directions. Each swap stays in the box and uses a commuting square. Thus the transport along a shortest path is independent of that path modulo $\simeq$, with inverse along the reversed path. For adjacent cells the path to the farther one may end with the edge from the nearer one. Consequently, transported edge maps become identity modulo $\simeq$ in both directions.

A reading consists of transport out, the projected variable and transport back. Products of cell variables read as products because transport and its inverse cancel. The same argument works for neighbor expressions. A mask is replaced by its scalar bit on the relevant cell by \eqref{zeros}. This proves the assertions.
\end{proof}

\subsection{A single rejected table}

Put
\begin{equation}\label{avail}
 A=I-O+EO .
\end{equation}
At a nontick in the intended models $A$ is identity even if $E=0$. A negative tick means a tick for $n\notin W_i$. This terminology does not indicate a decision by the printing algorithm.

\begin{prop}\label{reject}
Fix $i$ and $n\notin W_i$, and take $h=h(i,n)$. Along any sequence with $\delta/N\to0$,
\[
 \rk(A|_{D_{i,h}})/N\longrightarrow0 .
\]
\end{prop}
\begin{proof}
By Lemma~\ref{readings} induction over the fixed times $0,\ldots,h$ identifies the readings of the $L_s$ with the scalar indicators of the correct history modulo $\simeq$. At boundary sites all outward ordinary reads vanish, giving the correct exterior value. At the base the signal is one.

On this grid $E$ reads as one idempotent modulo $\simeq$. Each $G_j$ depends only on $x_j$ modulo $\simeq$ by connectivity of the slice with this coordinate fixed. The equal-coordinate equations identify the three readings for a given label. The restrictions at zero and one give the prescribed values. The data bits at the final time impose the required products by \eqref{localtable}.

Let $E_0$ represent the common reading of $E$. Retain its action on the invariant subspace $\ker(E_0^2-E_0)$ and extend by zero on a complement. This gives an idempotent $E'$ differing in rank distance by $o(N)$. Compress the readings of $G_j,H_j$ by $E'$ and restrict to $\im E'$. Extended by zero on $\ker E'$, these operators differ from the readings by rank $o(N)$ by \eqref{localinverses}. Hence all products and inverse identities have rank error $o(N)$ on that image.

If $p=\rk E'$ had positive ratio to $N$ along a subsequence, pass to one where $p/N$ is bounded below. All errors there are $o(p)$. Each compressed label has nullity $o(p)$ by its approximate inverse. A square matrix of nullity $l$ is at rank distance at most $l$ from an invertible matrix by mapping a kernel basis to a complement of the image. Correct the labels this way and take the prescribed $I,-I$ for the first two. No triple acquires more than $o(p)$ additional error. This contradicts Theorem~\ref{tp} for this one table. Thus $p/N\to0$.

The reading of \eqref{avail} is that of $E$ modulo $\simeq$, since the signal reads as identity. Projection back to the base changes the restriction by $o(N)$ in rank. This proves the result.
\end{proof}

The proposition supplies no simultaneous rate in $i,h$. In particular it cannot be summed over all negative ticks with weights chosen under the assumption of such a rate. The next construction makes the proposition necessary only at a point where a supporting inequality has already become an equality.

\section{Comparing dimensions across cells}\label{comparisons}

The next equations distinguish two situations that can produce very similar finite approximations. An arbitrarily long initial list of tests can always be accommodated by reducing the mass one asks to transport. In contrast, accommodating the entire list with a \emph{fixed positive} mass is possible exactly when the negative ticks form a finite set.

\subsection{Implementing a rank inequality}

Suppose that a list of maps on block copies of $V_a$ is to have total rank at most the sum of ranks of target maps on other cells. Use a block diagonal $P$ on the source side, and for each target use $Q_j$ on the cell with address $f_j(a)$. Here $f_j$ is a fixed integral affine injection on the active addresses. The target list may contain repeats. Write $R$ for the source mask and let all counters and masks act diagonally on block copies as required. With fresh rectangular block matrices impose
\begin{equation}\label{compare}
 PR=\sum_j B_jQ_j H_j,\qquad
 C_bH_j=H_j(f_j(C))_b\quad\text{for every counter }b .
\end{equation}
The entries of $f_j(C)$ are affine expressions, with scalar terms multiplied by the identity. The symbols $B_j,H_j$ in each comparison are local to it. Their indices do not refer to the earlier counter or table variables.

\begin{lem}\label{comp}
For each active address the inequality
\[
 \rk(P|_{V_a^{\oplus l}})\leq
 \sum_j\rk(Q_j|_{V_{f_j(a)}^{\oplus l_j}})+O(\delta)
\]
holds uniformly, with $l,l_j$ the respective column block counts. Conversely, on diagonal counter models where $P,Q_j$ preserve their cells, all exact inequalities of this form lift simultaneously to \eqref{compare}. One may discard exceptional source cells at rank cost at most a fixed multiple of their total dimension in the first equation.
\end{lem}
\begin{proof}
At an active address the mask can be dropped on the source at cost $O(\delta)$. Each $H_j$ lands in the target copies at cost $O(\delta)$ by the nine counter equations. After projecting there, subadditivity proves the stated inequality. The constants depend on the block counts and test masks. In particular they do not involve the size of the coordinates in $f_j(a)$, since the counter equations are imposed directly and $f_j(C)$ acts by the exact scalar on the source.

For the converse, a linear map of rank at most that of another factors through the latter by maps on both sides. Indeed identify a subspace of the latter image with the former image, choose a section over this subspace and extend the maps to complements. Apply this to the block diagonal of the target maps, splitting the resulting two factors into a column and a row. For each $j$ assemble the forward maps on the active cells, taking zero elsewhere. Assemble the return maps on their targets. The address injection ensures there are no incompatible prescriptions for a given return map. A repeated target uses its own return map. Arbitrarily different comparisons have disjoint auxiliary letters.

On a discarded cell choose zero forward maps. Their counter equations remain true even if a target coordinate would be outside the model. The first residual has rank bounded by the number of source copies times the discarded dimension. This proves the assertion.
\end{proof}

The two-sided equality of two ranks is imposed by two inequalities. When both sides contain summands at different addresses, a direct reversal of \eqref{compare} is not always legitimate. Below we explicitly move such summands to a common cell before reversing.

\subsection{A recurrence at the bases}

Use two cell idempotents $X_*,Y_*$ supported on bases. In addition to commuting with all counters each is required to equal itself times the mask
\[
 M Z_{y_0} Z_{x_1} Z_{x_2} Z_{x_3}
\]
on the right. Let $x_{i,h},y_{i,h}$ be the ranks of their restrictions to $D_{i,h}$ as maps into the ambient space. Throughout this subsection these are unnormalized ranks. Impose the following comparisons using Lemma~\ref{comp}:
\begin{align}
 x_{i,h}&=16x_{i,h+1},\label{xlaw}\\
 2y_{i,h}&\leq x_{i,h}+y_{i,h+1},\label{ylaw}\\
 2y_{i,h}&\leq \rk(A|_{D_{i,h}})+\dim D_{i,2h}+y_{i,h+1}.
 \label{alaw}
\end{align}
A displayed comparison stands for equations with an $O(\delta)$ error allowed in the resulting numerical relation on arbitrary assignments.

The forward address map increments $x_0,y_1,y_2,y_3$ by one and leaves the other coordinates unchanged. For the reverse inequality of \eqref{xlaw}, begin with sixteen source copies at the higher base and subtract the increment. Include the extra mask $I-Z_{x_0}$ so the step down is required only at positive level. The dimension term in \eqref{alaw} uses the identity matrix at the address obtained by doubling the eight grid coordinates while fixing $\iota$. All these maps are injective on their active sets. The identity map handles a term at the source itself.

The coefficient sixteen in \eqref{xlaw} is the ratio of successive nominal dimensions in \eqref{dimD}. Thus in a zero-error limit $x$ occupies a constant fraction of the available dimension along a fixed row. The doubled level in \eqref{alaw} provides an extra space whose ratio to that dimension tends to zero. This ratio, unlike the actual size of a computation error, is known in advance.

\begin{lem}[A uniform bound]\label{uniform}
For all assignments and all $i,h$,
\begin{equation}\label{uniformeq}
 x_{i,h}=16^{-h}x_{i,0}+O(\delta),\qquad
 y_{i,0}\leq c x_{i,0}+O(\delta),\qquad c=\frac{16}{31}.
\end{equation}
\end{lem}
\begin{proof}
Dividing the first recurrence by sixteen bounds the error at the next level by one sixteenth of the previous error plus $O(\delta)$. Iteration gives the first formula. Multiply \eqref{ylaw} by $2^{-h-1}$ and sum from zero through $H$. The terminal contribution is at most $2^{-H-1}N$. Sending $H$ to infinity and using the first estimate gives
\[
 y_{i,0}\leq \sum_{h\geq0}2^{-h-1}16^{-h}x_{i,0}
                  +O(\delta).
\]
The sum of coefficients is $(1/2)/(1-1/32)=16/31$.
\end{proof}

\subsection{What equality implies}

For a sequence with $\delta/N\to0$ we can pass to a diagonal subsequence on which every $x_{i,h}/N$ and $y_{i,h}/N$ converges. Denote the limits by $\bar x_{i,h},\bar y_{i,h}$. All belong to $[0,1]$. At every fixed address the error allowances in the comparisons vanish.

\begin{prop}[Positive equality]\label{positive}
If
\[
 \bar y_{i,0}=c\bar x_{i,0},\qquad \bar x_{i,0}>0 ,
\]
then $i\in\COF$. In fact for every negative tick $h$ of row $i$,
\begin{equation}\label{subsidy}
 \bar x_{i,0}\leq m_i16^{-h}.
\end{equation}
\end{prop}
\begin{proof}
The slacks
\[
 b_h=\bar x_{i,h}+\bar y_{i,h+1}-2\bar y_{i,h}
\]
are nonnegative. Equation \eqref{uniformeq} and telescoping give
\[
 \sum_{h\geq0}2^{-h-1}b_h=c\bar x_{i,0}-\bar y_{i,0}=0 .
\]
Thus every $b_h=0$. At a fixed negative tick, \eqref{alaw} and Proposition~\ref{reject} now give
\[
 16^{-h}\bar x_{i,0}=\bar x_{i,h}
     \leq m_i16^{-2h}.
\]
This is \eqref{subsidy}. Infinitely many negative instances have unbounded distinct ticks, which would imply $\bar x_{i,0}=0$.
\end{proof}

The comparison with a doubled level is a way to allow finitely many failures without knowing their locations. Removing this term would let a single negative tick force the mass to zero. Replacing it by the full base dimension would permit every failure and destroy the test. The strict decay of the available fraction is the relevant feature.

\section{A single affine parameter}\label{parameter}

The equations so far compare infinitely many indices in parallel by the same finite instructions. We next extract three moments with a fixed list of ranks. This permits the parameter to appear only in a linear form, outside the equations. Keeping the supporting slope variable will remove the quadratic dependence from the rows.

\subsection{Discounting along the ninth coordinate}

Consider ranks $b_i$ of a cell idempotent supported at grid level zero. The support condition uses the product $R_0$ of the eight individual grid zero tests, leaving $\iota$ free. Add a similarly supported cell idempotent with ranks $u_i$ and impose
\begin{equation}\label{avg}
 2u_i=b_i+u_{i+1}.
\end{equation}
For precision, introduce another idempotent of ranks $v_i$ and impose $v_i=u_{i+1}$ by comparisons in both directions. Use translation of $\iota$ by one and its inverse, with the positive-index mask $I-Z_\iota$ in the latter case. Now compare $2u_i=b_i+v_i$ in both directions at the same address. This proves \eqref{avg} up to $O(\delta)$ uniformly. In the exact models $v_i$ fits in its address because the next cell has half the size.

For a bounded sequence $b$ define
\[
 (Tb)_i=\sum_{j\geq0}2^{-j-1}b_{i+j}.
\]
Unrolling \eqref{avg}, with the terminal part bounded by $2^{-l}N$ after $l$ steps, gives $u_i=(Tb)_i+O(\delta)$. The operator has norm one on bounded sequences. Consequently a fixed number of repetitions incurs $O(\delta)$ total error. Reading the output idempotent multiplied on the right by $Z_*$ gives $u_0+O(\delta)$ as an ordinary matrix rank by Lemma~\ref{kernel}.

For initial sources take cell idempotents supported at grid level zero and equate them to $X_* R_0$ and $Y_* R_0$ respectively. The restrictions have ranks $x_{i,0},y_{i,0}$ up to $O(\delta)$ by the scalar readings of the masks. Use three successive applications of \eqref{avg} on the $x$ source and one on the $y$ source. Denote the three readout ranks by $U_1,U_2,U_3$ and the last by $V$.

\begin{lem}[Moment formulas]\label{moments}
With $\omega_i=2^{-i-1}$ put
\[
 X=U_1,\qquad M_1=2U_2-U_1,\qquad
 M_2=8U_3-6U_2+U_1 .
\]
Then
\begin{align*}
 X&=\sum_{i\geq0}\omega_i x_{i,0}+O(\delta),&
 V&=\sum_{i\geq0}\omega_i y_{i,0}+O(\delta),\\
 M_j&=\sum_{i\geq0}i^j\omega_i x_{i,0}+O(\delta)
        \qquad (j=1,2).
\end{align*}
\end{lem}
\begin{proof}
The convolution of $l$ copies of the sequence $2^{-i-1}$ at $i$ is
\[
 2^{-i-l}\binom{i+l-1}{l-1}.
\]
Indeed each weak composition gives the same weight. For $l=1,2,3$ the multipliers of $\omega_i$ are $1,(i+1)/2,(i+1)(i+2)/8$. The combinations in the statement isolate $1,i,i^2$. The uniform error estimate for each readout was proved above.
\end{proof}

\subsection{Removing the equations}

Let $D$ be the sum of the ranks of the residuals of all the equations now imposed, counting scalar block entries separately. Thus $\delta\leq D\leq l\delta$ for a fixed $l$. No equation has involved the input $e$. There are four readout matrices and a fixed list of residual matrices. Every one is a square noncommutative polynomial with integer coefficients.

For a real parameter $t\geq0$ put
\begin{equation}\label{support}
 m(t)=\max_{i\in\N}(2ti-i^2)
      =t^2-\dist(t,\N)^2,\qquad s(t)=1+m(t).
\end{equation}
Thus $m(t)\geq0$. Denote the finite set of maximizing indices by $I(t)$. There is one nearest integer except at positive half-integers, where there are two. For a fixed sufficiently large positive integer $B$ define
\begin{equation}\label{objective}
 Y_t=c^{-1}V-M_2+2tM_1-B(1+t)D .
\end{equation}
In this section $X,Y_t$ are preliminary forms on the list of polynomial ranks. We will realize them on the two requested sources later.

There is a subtlety in making the penalty affine. Direct subtraction of $s(t)X$ after replacing $X$ by a series could incur a quadratic error. Choose a positive integer $K_0$ at least the absolute constant in the first formula of Lemma~\ref{moments}. Use the corrected first coordinate
\begin{equation}\label{correctX}
 X^+=X+K_0D .
\end{equation}
It is nonnegative on arbitrary assignments, dominates the nonnegative series for $X$, and agrees with $X$ on the zero-defect face.

\begin{lem}\label{supportlemma}
One can choose $B$ independently of $t$ so that on every assignment
\begin{equation}\label{strict}
 Y_t\leq s(t)X^+-(1+t)D .
\end{equation}
\end{lem}
\begin{proof}
Before the penalty, Lemmas~\ref{uniform} and \ref{moments} give the bound
\[
 \sum_{i\geq0}(1+2ti-i^2)\omega_i x_{i,0}+C(1+t)\delta .
\]
The coefficients in the sum are bounded above, after removing the factor $\omega_i$, by $s(t)$. Since $s(t)$ is positive, the sum is at most $s(t)X^+$. Take $B\geq C+1$.
\end{proof}

The choice in \eqref{correctX} is also useful when transporting the inequality to other cones. Every time we approximate several coordinates to an additive error, a multiple of the error bound can be added to the first coordinate instead of charging the error at a quadratic price to the second row.

\subsection{The limiting profiles}

Write $R$ for the list of ranks of the readout and residual matrices, and put
\[
 K_*=\overline{\{R/N:\text{all complex assignments in all orders }N>0\}}.
\]
It is compact because each rank lies between zero and $N$. The list of polynomials has no relations imposed as a condition on assignments. Direct sums, after repeating assignments to a common size, realize all rational convex combinations. Thus $K_*$ is convex. From this point on we apply our linear forms also to normalized vectors.

\begin{prop}\label{onlyif}
If a point of $K_*$ satisfies $Y_t=s(t)X^+$ and $X^+>0$, then $I(t)\cap\COF\ne\varnothing$.
\end{prop}
\begin{proof}
By \eqref{strict} the normalized residual sum vanishes. Pass to a sequence of actual assignments tending to the point and a diagonal subsequence as in Proposition~\ref{positive}. The series for the moments pass to the limit by domination by a constant times $(1+i^2)\omega_i$. We obtain
\begin{align*}
 0={}&s(t)X^+-Y_t\\
 ={}&\sum_i\omega_i(\bar x_{i,0}-c^{-1}\bar y_{i,0})
      +\sum_i\omega_i\big(m(t)-2ti+i^2\big)\bar x_{i,0}.
\end{align*}
Both sums have nonnegative terms. Since $X^+=\sum_i\omega_i\bar x_{i,0}>0$, some index has positive mass. It must maximize $2ti-i^2$ and must satisfy the positive equality of Proposition~\ref{positive}.
\end{proof}

\section{Finite models and limiting slopes}\label{models}

We next show that the upper bound has just the desired equality cases. It is essential that models for a fixed finite target horizon be allowed to converge in the source before passing to successively larger horizons.

\subsection{A finite box}

Use all addresses $a\in[0,L]^9\cap\N^9$. Let the coordinate summands and total space have dimensions
\begin{equation}\label{box}
 d_a=M_L2^{9L-\sum_j a_j},\qquad
 N=M_L(2^{L+1}-1)^9
\end{equation}
respectively. $M_L$ is a positive integer chosen sufficiently divisible below. The counters act by the indicated scalars. Use the exact zero tests, with the inverse of the scalar off its zeros and zero on them for $Z'(B)$.

For an individual counter coordinate $j$, identify two copies of the space at value $r+1$ with the space at $r$, holding all other coordinates fixed, for $0\leq r<L$. Use the two inclusions as $D_s$ and the two coordinate maps in the reverse direction as $B_s$. Use zero at the absent endpoints. In \eqref{counter1} only the range sum fails, at value $L$. The fraction of all dimensions in this slice is $(2^{L+1}-1)^{-1}$. The commutators in \eqref{counter2} hold exactly.

Identify spaces of each fixed total coordinate sum by common ordered bases. Every shift uses this identification wherever the target exists and is zero otherwise. Shifts in different directions commute even at a cutoff because they affect disjoint coordinate pairs. The inverse equations can fail only on upper cutoff slices. Thus all these errors have vanishing normalized rank.

On complete grids $h\leq L$ at all indices $i\leq L$ run the actual computation and set the corresponding indicators to zero or identity. On incomplete grids use zero cell variables. The total fraction of dimensions of incomplete grids is at most
\[
 \sum_{h>L}(h+1)^4 16^{-h}.
\]
Indeed each such address has the eight-coordinate sum $4h$ and there are at most $(h+1)^4$ choices there. The ninth coordinate sums out against its normalizing factor. The grid shifts preserve the four pair sums, so there are no edges from a complete to an incomplete grid. Off the mask $M$ use zero cell variables as well.

At a positive tick on a complete grid take $E=I$ throughout the grid, choose an exact table solution and its inverses for the $G_j,H_j$ according to their spatial coordinates, and set unused labels to identity. If needed extend the list with the prescribed labels at coordinates zero and one. At every other complete level take $E,G_j,H_j$ all zero. These choices satisfy \eqref{localinverses}--\eqref{localtable} and commute with the required shifts. Only finitely many exact solutions are called for at any $L$. Their dimensions can all divide $M_L$, so repetition gives the correct sizes at each cell.

The construction makes no algorithmic use of a decision about the tables. We are proving existence of witnesses in a closure. The rows of the reduction will depend only on the finite program that prints the lists.

\subsection{A chosen row}

Fix an index $j$ and take $L>j$. Fix a horizon $H$ with $2H\leq L$. Choose rational $0<a\leq1$ with
\begin{equation}\label{choice}
 a\leq16^{-h}\quad\text{at every negative tick of row }j
                        \text{ through }H.
\end{equation}
Such a choice always exists, for instance $16^{-H}$. Write $d_{j,h}$ for the dimension of $D_{j,h}$ in \eqref{box}. On row $j$ prescribe
\begin{align}
 x_{j,h}&=a d_{j,h}\qquad(0\leq h\leq L),\nonumber\\
 y_{j,h}&=0\qquad(h>H),\qquad
 2y_{j,h}=x_{j,h}+y_{j,h+1}\quad(0\leq h\leq H).
 \label{prescribe}
\end{align}
Use zero on other rows and off the bases. By the finite geometric sum, $y_{j,h}\leq c x_{j,h}$ where it is prescribed backwards. Choose $M_L$ further divisible so that all ranks are integral. The idempotents can be coordinate projections of the indicated sizes.

At a negative tick through $H$ the doubled base in \eqref{alaw} has dimension $16^{-h}d_{j,h}$, enough by \eqref{choice}. At all other times through $H$, the matrix $A$ restricts to identity at the base. Hence all comparisons for $y$ hold at active cells. Above $H$ the left sides for $y$ vanish, so no doubled target outside the box is needed. For $x$ only the forward comparison at $L$ can fail. Its normalized cost tends to zero by \eqref{box}. For each comparison with zero source, use zero auxiliary maps even when the target is absent. Lemma~\ref{comp} realizes the rest.

For the level-zero averages work backwards from zero beyond $L$. The next base in the ninth coordinate has half the current dimension, so the rank of its copy $v_i$ fits. If $b_i$ fits, then $(b_i+v_i)/2$ also fits. Repeat for all averages, again clearing the finitely many denominators by increasing $M_L$. The terminal comparisons use zero at the missing next index. All other auxiliary maps on unused cells can be taken zero. In particular all normalized residual ranks tend to zero, independently of the growth of $M_L$.

\begin{lem}[Slopes]\label{slopes}
For fixed $a,j,H$ as above and $L\to\infty$ a subsequential limit in $K_*$ has
\begin{equation}\label{slope}
 X^+=\omega_j a m_j>0,\qquad
 \frac{Y_t}{X^+}=2tj-j^2+
 c^{-1}\sum_{h=0}^H 2^{-h-1}16^{-h}.
\end{equation}
If $j\in\COF$ one may take a fixed $a>0$ and $H=\lfloor L/2\rfloor$. Then the last term of the slope is one.
\end{lem}
\begin{proof}
The fraction $d_{j,0}/N$ converges to $m_j$ by \eqref{box}. Only the indicated row contributes to the moments, with its prescribed level-zero input. Unrolling \eqref{prescribe} gives
\[
 y_{j,0}=x_{j,0}\sum_{h=0}^H2^{-h-1}16^{-h}.
\]
The errors vanish after normalization and compactness gives a limit. If the complement of $W_j$ is finite there are only finitely many negative ticks. Choose $a$ satisfying \eqref{choice} at all of them, including those beyond the early horizons. The sum then tends to $c$ as claimed.
\end{proof}

\subsection{A wedge whose top changes with the parameter}

\begin{prop}\label{wedge}
For each real $t\geq0$, the image of $\cone K_*$ under $(X^+,Y_t)$ lies in $x\geq0,\ y\leq s(t)x$. It has points with $x>0$ and slope arbitrarily close to $s(t)$. There is a point of that slope with $x>0$ exactly when $I(t)\cap\COF\ne\varnothing$.
\end{prop}
\begin{proof}
The inequality is \eqref{strict}. Since $K_*$ is convex, any nonzero conic combination is a positive multiple of a single point. Necessity follows from Proposition~\ref{onlyif}. Pick a maximizing $j$ and use Lemma~\ref{slopes}, first at each fixed $H$ with a suitable $a$ and then over increasing $H$. The slopes approach $s(t)$, at loss $32^{-H-1}$ from it. When a maximizing $j$ is cofinite, the fixed choice of $a$ supplies the actual slope.
\end{proof}

For the near-slope assertion $a$ may tend to zero \emph{between} different limits in $K_*$. There is no normalization of the mass to one within that compact set. Only after taking a limit at a fixed horizon may one scale on the cone to obtain $x=1$. This distinction is exactly what permits nonclosedness.

\section{Direct realization by subspaces}\label{subspace}

We now transfer the list of polynomial ranks to an ordinary subspace rank cone. This route avoids the graph construction entirely. The underlying operations are the familiar graph-of-a-map constructions in a coordinatized subspace lattice, compare von Neumann \cite{vN} and Herrmann \cite{Herr}. For our purpose one needs a quantitative version valid for \emph{arbitrary} assignments of the subspaces.

\subsection{A distance and a finite list of penalties}

For two subspaces of a common space put
\[
 d(U,V)=\dim U+\dim V-2\dim(U\cap V).
\]
This quantity is a linear form in ranks. It is the subspace distance used, for example, by Koetter and Kschischang \cite{KK}. For the triangle inequality, the two subspaces $U\cap V$ and $V\cap W$ inside $V$ have intersection contained in $U\cap W$. Taking dimensions gives the assertion. Both operations $U\mapsto U+W$ and $U\mapsto U\cap W$ are nonexpansive for this distance. For nested inputs their codimension difference cannot increase, by the quotient map for sums and the inclusion of quotients for intersections. Pass through the intersection of general inputs. It follows also that the absolute change in dimension is at most the distance.

For a proposed inclusion $A\subseteq B$ take its cost to be
\[
 [A:B]=\dim(A+B)-\dim B.
\]
This is nonnegative and equals the codimension of $A\cap B$ in $A$. Rank coordinates allow sums of named spaces without any extra names. For each desired intersection $A\cap B$ introduce a new subspace $T$ and charge
\begin{equation}\label{meet}
 \dim A+\dim B-\dim(A+B)-\dim T+2[T:A]+2[T:B].
\end{equation}
This nonnegative charge dominates $d(T,A\cap B)$, since $[T:A\cap B]\leq[T:A]+[T:B]$. It is zero on the correct intersection. Sums can also be assigned new names by charging $d(T,A+B)$. In particular, every finite expression made of sums and intersections can be evaluated with fresh names, with errors bounded by a fixed multiple of the total cost. To see this formally, induct over the expression tree, using the triangle inequality and the two nonexpansive estimates at each node. A reused expression can simply be counted with multiplicity.

\subsection{Three axes and a common dimension}

\begin{thm}[Polynomial ranks on a subspace cone]\label{subtransfer}
Let $R$ be the ranks of a fixed finite list of square integral noncommutative polynomials on a tuple of matrices of order $N$. There is an effective finite list of subspace names, a nonnegative integer linear form $G$ on their rank cone and selected coordinates $r_j$ with the following properties. Put $d$ equal to the rank of the full list.
\begin{enumerate}
\item Every matrix tuple has an arrangement with $G=0$, $d=3N$ and $(r_j)=R$.
\item For any arrangement with $d>0$, some point $p$ in the normalized polynomial profile set satisfies
\[
 \|(r_j)-(d/3)p\|_\infty\leq C G
\]
with a constant depending only on the fixed list. The profile can be taken from an actual tuple. On the closed rank cone it can be taken from the closure of the normalized profile set.
\item There is an arrangement with $G>0$ and all selected coordinates zero.
\end{enumerate}
These assertions hold over the same field as the matrix tuples, with no characteristic restriction. The normalized profiles are the vectors $R/N$.
\end{thm}

\begin{proof}
Use three named axes $L_1,L_2,L_3$, two diagonal spaces $J_{12},J_{13}$ and one graph name $T_b$ for each free letter, between axes 1 and 2. Add a spare space $L_*$ and all auxiliary names required for the finite lattice expressions below. Write $W$ for the full sum. Charge
\begin{equation}\label{axes}
 \dim W-\dim(L_1+L_2+L_3),\qquad
 \sum_j\dim L_j-\dim(L_1+L_2+L_3).
\end{equation}
For a proposed graph $T$ from $L_j$ to $L_k$ charge
\begin{equation}\label{graphcost}
 [T:L_j+L_k]+\dim(T\cap L_k)+[L_j:T+L_k].
\end{equation}
Here $\dim(T\cap L_k)$ is computed directly by the dimension formula. Charge \eqref{graphcost} in both directions for each $J$ and in the indicated direction for each $T_b$. Let $G$ be the sum of all charges including those for the lattice expressions. All coefficients are integers. There is no penalty attached to a value of a polynomial, only to the constructions used to read its rank.

First replace the three axes by smaller independent spaces $L'_j$ spanning their sum. Keep the first and, successively, take a complement in each next axis to its intersection with the sum of the preceding axes. Their total loss in dimension is the second cost of \eqref{axes}. All terms of \eqref{graphcost} change by $O(G)$ since each dimension of a lattice expression changes by at most the sum of the changes of its input occurrences.

Here are the details of correcting a graph between independent spaces $U,V$. First intersect $T$ with $U+V$, losing $[T:U+V]$ dimensions. Discard the resulting intersection with $V$ by taking a complement. This costs $\dim(T\cap V)$. The remaining space is a graph on a subspace $U_0\subseteq U$, whose codimension in $U$ is $[U:T+V]$. Indeed
\[
 U\cap(T+V)=\operatorname{pr}_U(T\cap(U+V)).
\]
Discarding the vertical kernel does not affect that projection. Extend the map to $U$ arbitrarily. The resulting graph is at distance at most \eqref{graphcost} from $T$. We use the convention that the graph of $A$ has vectors $(x,-Ax)$.

For the diagonals we have both directed costs. Each corrected graph in one direction has dimension that of the source. Applying the distance bound in both directions to the original $J$ shows that the two axis dimensions differ by $O(G)$. Let $m$ be the minimum of the three independent axis dimensions and shrink them to $m$ each. This changes all costs by at most $O(G)$ and
\begin{equation}\label{scaledim}
 |d-3m|=O(G)
\end{equation}
by \eqref{axes}. Apply the graph correction again on the equal axes. For a diagonal the resulting map has kernel of dimension $O(G)$, by the intersection term with the source in the reverse cost and the graph correction bound. Modify it on its kernel to make an isomorphism, at distance at most twice the kernel dimension between graphs. The two corrected isomorphisms identify all three axes with one common space of dimension $m$. In these identifications the corrected diagonals are graphs of identity. Each corrected $T_b$ is the graph of an arbitrary square matrix on this common space.

\paragraph{Arithmetic of graphs.}
Write $[A]_{jk}$ for the graph of $A$ from axis $j$ to axis $k$ in the corrected configuration, and use $L_j$ again for the corrected axes. For distinct $j,k,l$,
\begin{equation}\label{compose}
 ([A]_{jk}+[B]_{kl})\cap(L_j+L_l)=[BA]_{jl}.
\end{equation}
The equation in the middle coordinate is $-Ax+y=0$. This proves the sign convention and the order of multiplication. The two identity graphs can be read in either direction, and \eqref{compose} gives the third. Composing with identities moves either endpoint of an arbitrary graph to the unused axis. These moves connect all six ordered pairs of distinct axes. For example, one may successively use
\[
 12,\quad 13,\quad 23,\quad 21,\quad 31,\quad 32,\quad 12.
\]
Thus multiplication of arbitrary words is available.

Given $[A]_{12}$ and $[B]_{13}$ form
\[
 H=([A]_{12}+L_3)\cap([B]_{13}+L_2).
\]
Its vectors are $(x,-Ax,-Bx)$. It follows that
\[
 (H+[I]_{32})\cap(L_1+L_2)=[A+B]_{12}.
\]
To obtain negation using only sums and intersections, take
\[
 H'=([A]_{12}+L_3)\cap([I]_{13}+L_2).
\]
The vectors are $(x,-Ax,-x)$. Project away the first coordinate by adding $L_1$ and intersecting with $L_2+L_3$. The result is $[-A]_{32}$, since the input at axis three is $-x$ and the output coordinate at axis two is $-Ax$. In characteristic two this is also the correct identity. The zero map has graph $L_1$ from 1 to 2. This realizes any polynomial by a finite expression.

For each required rank take a fresh name for the value of
\[
 ([A]_{12}+L_1)\cap L_2 .
\]
Its dimension equals the rank of $A$. In the corrected configuration all these dimensions are actual polynomial ranks on $m$-dimensional matrices. The earlier induction using \eqref{meet} shows that each of the original named dimensions differs from its corrected value by $O(G)$. If $m>0$, divide the corrected rank vector by $m$ to obtain $p$ and apply \eqref{scaledim}, using $0\leq p_j\leq1$. If $m=0$, then $d=O(G)$, so any profile in size one works after increasing the constant.

Conversely take three independent copies of the given space and all the indicated graphs and exact lattice values. Set the spare space to zero. Every charge vanishes and the selected ranks are exactly the requested ones. With only the spare space nonzero, the first charge of \eqref{axes} is positive and every selected coordinate is zero.

Finally, normalized arrangement ranks at $d=1$ are dense in the corresponding closed section when normalized by their actual dimension. Indeed direct sums give rational convex combinations after repetition, and all coordinates are in $[0,1]$ on that section. Take a convergent subsequence of the bounded profiles in the estimate. At $d=0$ all coordinates vanish. This proves the assertions on the closed cone.
\end{proof}

\subsection{Paying for a change of coordinates}

We record the general argument once since it applies to two rather different realizations of polynomial ranks. In this argument the price for the first coordinate is essential even when only the second row varies.

\begin{lem}\label{payment}
Let $C$ be a convex cone with a nonnegative linear size $d$, a nonnegative linear cost $G$ and a linear vector $r$ of nonnegative readouts. Suppose that for some $b>0$ and all $v\in C$,
\begin{equation}\label{costhyp}
 \|r(v)-b d(v)p\|_\infty\leq K G(v)\quad\text{for some }p\in K_* .
\end{equation}
Suppose each $p\in K_*$ occurs with $G=0$ and $r=b d p$ at positive size. Then there are positive integers $k,l$ such that the two forms
\begin{equation}\label{transferrows}
 \mathcal X=X^+(r)+kG,\qquad
 \mathcal Y_t=Y_t(r)-l(1+t)G
\end{equation}
satisfy $\mathcal X\geq0$ and $\mathcal Y_t\leq s(t)\mathcal X$ on $C$ for all $t\geq0$. Equality at positive $\mathcal X$ holds for some point exactly when $I(t)\cap\COF$ is nonempty. Slopes approach $s(t)$ in every case.
\end{lem}
\begin{proof}
Choose $k$ greater than $K$ times the coefficient one-norm of $X^+$. Then $\mathcal X\geq b d X^+(p)$, with an excess at least a positive multiple of $G$. The coefficient one-norm of $Y_t$ is at most $K'(1+t)$ for fixed $K'$. Take $l>KK'+1$. Consequently
\[
 \mathcal Y_t\leq b d Y_t(p)-(1+t)G
 \leq s(t)\mathcal X-(1+t)G .
\]
Equality forces $G=0$. If $\mathcal X>0$ then $d>0$ by \eqref{costhyp}. Proposition~\ref{wedge} and the hypothesized lifts give both implications and the approximation statement.
\end{proof}

For the full wedge we still need a downward vertical ray. The first coordinate correction in \eqref{transferrows} need not vanish on a configuration with positive cost. We therefore adjoin a free coordinate rather than trying to use a defective configuration to produce this ray.

\begin{proof}[Proof of the subspace assertion of Theorem~\ref{main}]
Apply Theorem~\ref{subtransfer} to the readouts and all residuals in Section~\ref{parameter}. Every normalized profile in the closure has a lift of size one and cost zero by compactness of the normalized arrangement section, using the exact realizations with $d=3N$. Apply Lemma~\ref{payment} with $b=1/3$.

Adjoin one more named subspace $U_\diamond$, unused in any earlier expression, including $d$. Keep $\mathcal X$ and subtract $\dim U_\diamond$ from $\mathcal Y_t$. Forgetting the new subspace always gives a point of the old cone by continuity. Every old point extends with $U_\diamond=0$ by taking limits of the corresponding extensions of arrangements on the old list. With all old spaces zero the extra subspace gives the downward vertical ray. Hence conic addition and scaling give all points of strictly smaller slope at positive first coordinate. The inequality forces $y\leq0$ at $x=0$ and the new subtraction cannot create equality at positive first coordinate.

We have proved the assertion with slope $s(t)$ and the criterion $I(t)\cap\COF\ne\varnothing$. At $t=e\in\N$ the slope is $1+e^2$ and the unique maximizing index is $e$. All coefficients are rational and the forms are affine in $t$, so clearing one fixed common denominator gives integer forms $X,Y,Z$ as in \eqref{pencil}. The simulation was over $\C$. Lemma~\ref{dense} transfers the result to every characteristic-zero field.
\end{proof}

\section{Polynomial ranks from packings}\label{graph}

We turn to the second source in Theorem~\ref{main}. The linear rank argument above did not use this section. Conversely, a packing can be converted to subspaces by a short argument given below. The purpose of a separate graph proof is to control both its incidence pattern and the error in reading a whole list of ranks.

We work over any field $K$ of characteristic different from two for the transfer in this section. The computation and the final closedness theorem still use characteristic zero.

\subsection{From arbitrary matrices to diagonal outputs}

For a fixed list $Q_j$ of integral square polynomial expressions in free variables $B_1,\ldots,B_f$, take new variables $T_j$. Require
\begin{equation}\label{ranktests}
 T_j^2=T_j,\qquad Q_j=A_jT_jB'_j,\qquad
 T_j=C'_jQ_jD'_j
\end{equation}
with fresh factors. Each assignment of the free variables admits a solution of the new equations in its own size with all $T_j$ diagonal, since matrices of equal rank factor through one another. There is no requirement that different outputs be disjoint. Conversely, in any assignment satisfying the two factorizations to rank error at most $\eta$,
\begin{equation}\label{rankcal}
 |\rk T_j-\rk Q_j|\leq\eta .
\end{equation}
The idempotence equations are harmless in this direction. The original computation residuals, when included among the $Q_j$, are measured rather than set equal to zero. Thus arbitrary inputs of the computation can still be realized exactly as inputs to this new system.

\subsection{Four equal corners}

A sign means a letter required to square to one. Reversal fixes each sign and scalar and reverses the order in every product. In this subsection the sign equations always include their reversals. This is an algebraic operation, not an adjoint condition on matrices.

Following the four-corner device in \cite[Section 6.1]{Grenfell}, take signs $Z_1,Z_2,X_1,X_2$ commuting across indices and anticommuting within each pair $Z_l,X_l$. Put
\[
 P_\sigma=\tfrac14(I+\sigma_1Z_1)(I+\sigma_2Z_2),\qquad
 P=P_{(+,+)},\qquad U=X_1 .
\]
Include explicitly the identities
\[
 P_\sigma P_\tau=\mathbf1_{\sigma=\tau}P_\sigma,\qquad
 X_l P_\sigma X_l=P_{\sigma^{(l)}},
\]
where the indicated sign is flipped. In each expanded equation from \eqref{ranktests} replace each ordinary letter $A$ other than the $T_j$ by $P S_A U P$, using a fresh sign $S_A$. Replace the unit in a constant term by $P$. For the outputs use
\[
 T_j^*=(I+S_{T_j})/2,\qquad PT_j^*P=T_j^* .
\]
The superscript here names a new expression, without implying self-adjointness. Impose the resulting equations and their reversals.

\begin{lem}\label{signlemma}
Every assignment to the original free letters of size $N$ lifts to exact signs of size $4N$ with $\rk T_j^*=\rk Q_j$. Conversely, given exact involutions of order $d>0$ with all other equation residuals of rank at most $\eta$, there is a normalized profile $p$ of an actual tuple of the free letters such that
\[
 \left|\rk T_j^*-\frac d4p_j\right|\leq C\eta
\]
for all $j$ simultaneously.
\end{lem}
\begin{proof}
First choose the diagonal $T_j$ and the ordinary factors of \eqref{ranktests}. On four copies of the original space take the two binary sign diagonals and their coordinate flips. Order the blocks so $P$ selects the first one and $U$ exchanges the first two. For each ordinary variable other than an output, set
\[
 L_A=\begin{pmatrix}0&A\\ A\trans&0\end{pmatrix},\qquad
 S_A=\begin{pmatrix}L_A&I\\ I-L_A^2&-L_A\end{pmatrix}.
\]
Direct multiplication gives $S_A^2=I$ and the upper-left block of $P S_A U P$ is $A$. The reversed word has $A\trans$ in that block, with all other blocks zero in both cases. Take each $T_j^*$ to be the indicated diagonal projection on the first block and zero elsewhere. The corresponding sign is $2T_j^*-I$. All reversed equations hold because on that block they read as transposes, including the diagonal output variables. This proves the lifting assertion.

For the converse the four $P_\sigma$ sum identically to $I$, irrespective of commutation. Thus their ranks sum to at least $d$. The block matrix $(P_\sigma P_\tau)_{\sigma,\tau}$ factors through dimension $d$ and differs from $\diag(P_\sigma)$ by rank at most $16\eta$. Therefore the sum of the four ranks is at most $d+16\eta$. Conjugating by at most two flips gives pairwise rank differences at most $2\eta$. In particular
\[
 |\rk P-d/4|\leq 6\eta .
\]
Correct $P$ to an idempotent $P'$ on the kernel of $P^2-P$, extending by zero, at rank cost at most $\eta$.

Use the corner $\im P'$ of size $m$ with unit $P'$. Replace the compressed letters by $P'S_A U P'$ and the output expressions by $P'T_j^*P'$, extended by zero on $\ker P'$. The changes have rank at most $3\eta$ per expression by the support equations. The unit changes by at most $\eta$. Telescoping the fixed equations gives \eqref{ranktests} on the corner with errors $O(\eta)$. By \eqref{rankcal} all output ranks agree to $O(\eta)$ with ranks of the original polynomials on the same compressed tuple. If $m>0$ normalize that tuple by $m$ and use $|m-d/4|\leq7\eta$ and $0\leq p_j\leq1$. Otherwise $d\leq28\eta$ and any tuple in size one suffices.
\end{proof}

\subsection{The external event theorem}

An event presentation consists of a finite family of idempotent letters, partition lists of distinct letters and pairs of distinct letters called conflicts. In a partition the letters sum to the unit and multiply to zero pairwise in both orders. Both ordered products of each conflicting pair must also be zero. One may regard all within-list pairs as conflicts.

We use the following parts of \cite[Theorem 9.1 and Sections 9--10]{Ganz}. An effective event presentation is available for any finite system of signs with reversals over $\Z[1/2]$. For each original sign there is a named binary partition. In every solution in a unital associative $\Z[1/2]$-algebra the differences of the two binary events solve the original system. Conversely an exact sign solution lifts to an event solution over matrices of a fixed finite order over the algebra, with each original positive event repeated diagonally. We need neither the optional contradiction in characteristic two nor preservation of an involution.

We specify why both quantifiers in the event theorem are needed. The same named binary event may enter several conflicts. On exact solutions its positive part $p$ gives the sign $2p-I$. Under amplification its normalized rank is preserved. In the reverse direction one needs a \emph{linear} bound in the rank of residuals for all approximate assignments. An assertion restricted to exact finite-dimensional solutions alone would not imply the bound used here.

\begin{lem}[Residuals in the free algebra]\label{ideallem}
Let exact idempotents be substituted into an event presentation. Suppose each partition sum differs from the identity by rank at most $\eta$, and the products of conflicting pairs in both orders have rank at most $\eta$. The matrices $2p-I$ from the positive binary events are exact signs. Every sign relation of the input system evaluated on them has residual rank at most $K\eta$ for a fixed integer $K$.
\end{lem}
\begin{proof}
Work in the free unital associative algebra over $\Z[1/2]$ on the events, and let $J$ be the two-sided ideal generated by idempotence, partition and conflict relations. In the quotient the classes solve the event presentation. The binary difference equals twice the positive part minus identity there. By the universal-algebra assertion, every substituted sign residual belongs to $J$. Equivalently, it has a finite expression as a sum of products $A r B$ with $r$ a defining relation. After evaluation the rank of each summand is at most $\eta$ and these counts can be maximized over the finite list of equations. Exact involutivity follows directly from the idempotence of $p$ even before taking the quotient.

If desired the expressions giving $K$ can be found by enumeration, expanding both sides into words over the dyadic rationals. The cited result guarantees termination. This enumeration is unrelated to any search for a lower bound on errors of multiplication tables.
\end{proof}

\subsection{A graph of events}

Let $J$ now denote the graph of event conflicts, including all pairs from each partition. For a packing with ambient size $d$, write $p_v$ for its vertex ranks. At a list $L$ the sum of its idempotents is itself an idempotent with image the direct sum of their images. Hence the rank of the residual from the identity is precisely $d-\sum_{v\in L}p_v$. Define
\begin{equation}\label{deficit}
 \Delta=\sum_L\left(d-\sum_{v\in L}p_v\right).
\end{equation}
This nonnegative integer form is the shortfall in an objective weighting vertices by their list multiplicities. All readouts are ranks of named positive events.

By Lemmas~\ref{ideallem} and \ref{signlemma}, for every packing of $J$ the readouts differ by $O(\Delta)$ from $d/4$ times a normalized polynomial profile. Every actual profile is realized with $\Delta=0$ in some dimension by the exact lift. These assertions already give the analogues of Theorem~\ref{subtransfer} for a graph with no restriction on degrees. A different issue arises if copies of one event are placed at separate vertices. The ranks may agree while the images or kernels are unrelated. We next give a construction in which one linear cost controls both.

\section{Subcubic graphs of large girth}\label{sparse}

Here we can use a row with different coefficients at different vertices. We exploit this freedom to distribute the incidences of a single event over a path. The quantity needed is a bound on the residuals of the original event presentation. There is no need to round the entire new graph to a packing on the old graph.

\subsection{Edges and approximate partitions}

For an edge with endpoint idempotents $P,Q$, write
\[
 h(P,Q)=d-\rk P-\rk Q .
\]
Since $PQ=QP=0$, the matrix $I-P-Q$ is an idempotent of rank $h(P,Q)$. Thus $Q$ equals $I-P$ to exactly this rank cost. Along a path of even length the difference of its endpoint matrices has rank at most the sum of these costs. This follows by alternating the operation $T\mapsto I-T$ and using the triangle inequality for rank distance. In particular the estimate controls the matrices themselves, not just their ranks.

We also need a bound when only approximate annihilation holds. For idempotents $P_1,\ldots,P_b$ on $K^d$ write
\[
 R=\sum_{j\ne k}\rk(P_jP_k),\qquad
 a=\sum_j\rk P_j.
\]
\begin{lem}\label{lists}
One has
\[
 a\leq d+R,\qquad
 \rk(I-\textstyle\sum_j P_j)\leq d-a+R .
\]
\end{lem}
\begin{proof}
Let $A\colon\bigoplus_j\im P_j\to K^d$ add the components, and let $B$ have components $P_j$ into their images. The diagonal blocks of $BA$ are identities and its off-diagonal blocks have ranks $\rk(P_jP_k)$. Thus $BA$ agrees with the identity on a subspace of dimension at least $a-R$. On this subspace $A$ is injective, and on its image $AB=\sum_jP_j$ is identity. Both conclusions follow.
\end{proof}

\subsection{Replacing incidences by paths}

For every vertex $v$ of the event graph take $b_v=\max(1,\deg v)$ copies in a line. Replace each link between consecutive copies by a path of length two through a new vertex. Give every old incidence at $v$ its own copy, so no copy serves two old edges. The first copy is the representative of $v$.

Orient every old edge arbitrarily. Replace the edge from its assigned tail copy to its assigned head copy by a path of odd length $2k+1$, choosing $k\geq1$ with $2k+1\geq g$. Use disjoint new interiors. Call all edges in the copy lines and the first $2k$ edges of each odd path \emph{charged}. The last edge of each odd path is left uncharged. Write $H$ for the sum of $h$ over charged edges. This is a nonnegative integer linear form in the new graph ranks, including $d$.

Every copy has degree at most three. All interior vertices have degree two. A cycle must leave some copy line and traverse an entire odd path, so its length is at least $g$. Every subgraph with an edge has a vertex of degree at most two because every edge touches a path interior vertex. This proves the claimed graph bounds.

An exact packing of the old graph extends in the same size by using the old idempotent on all its copies and alternating complements along charged paths. After $2k$ steps the final interior matrix is the tail matrix. The uncharged edge is then valid by the original conflict. Hence $H=0$ in these extensions.

\begin{lem}\label{copy}
Let $P_v$ denote the representative idempotent in an arbitrary packing of the new graph, and $p_v=\rk P_v$. There exists a fixed positive integer $K$ for which
\begin{equation}\label{costG}
 G=\sum_L\left(d-\sum_{v\in L}p_v\right)+KH
\end{equation}
satisfies $G\geq H$, and all event residuals on these representatives have rank at most $G$.
\end{lem}
\begin{proof}
For an old edge $vw$ use the even paths from each representative to its assigned copy and the charged portion from the tail copy to the last interior vertex of the odd path. These three paths have disjoint edge sets. The two matrices at the uncharged edge annihilate in both orders. The endpoint inequalities and telescoping give
\[
 \rk(P_vP_w),\ \rk(P_wP_v)\leq H.
\]
For a partition of size $b$ apply Lemma~\ref{lists} with $R\leq b(b-1)H$. Thus its term in \eqref{costG} plus $b(b-1)H$ is nonnegative and dominates the partition sum error. Taking
\[
 K=1+\sum_L |L|(|L|-1)
\]
proves the assertion for all partitions and conflicts simultaneously.
\end{proof}

\begin{thm}[Sparse transfer of profiles]\label{sparsethm}
Given any fixed finite list of square noncommutative polynomial matrices of the form used in \eqref{ranktests}, there is a graph of the prescribed degree, degeneracy and girth with selected vertices and a nonnegative integer linear form $G$ on its packing cone. For every packing of positive size $d$ the selected rank vector $r$ satisfies
\[
 \|r-(d/4)p\|_\infty\leq C G
\]
for a normalized profile $p$ on an actual tuple. All actual profiles are attained at $G=0$ after this scaling. In the closed cone both statements hold using the closure of the profiles. All constructions work in characteristic different from two.
\end{thm}
\begin{proof}
Use the representatives of the named positive events of \eqref{ranktests}, with the event presentation for the four-corner equations. Lemmas~\ref{copy} and \ref{ideallem} give exact signs and sign equation errors of rank $O(G)$. Lemma~\ref{signlemma} gives the claimed vector approximation. The exact lifts of the sign and event systems extend over the paths with $H=0$, so the whole cost vanishes. Direct sums of packings give the rational convex combinations of normalized profiles by repetition. Since the normalized ranks belong to a finite cube, compactness gives both closure statements as in Theorem~\ref{subtransfer}. At size zero there is only the zero vector.
\end{proof}

The cost in \eqref{costG} need not be a constant minus the unweighted sum of vertex ranks on the normalized section. The degree-three assertion concerns linear images of the full packing cone. A claim about the ordinary unweighted optimum would require extra work.

\begin{proof}[Proof of the graph assertion of Theorem~\ref{main}]
Use Theorem~\ref{sparsethm} on the readout and residual list, and apply Lemma~\ref{payment} with $b=1/4$. Adjoin one isolated vertex $v_*$ and subtract its rank from $\mathcal Y_t$. The old coordinates still give a packing, with the same size. All old witnesses extend by assigning zero to this vertex.

For the downward ray we need the zero readouts at positive size \emph{and} zero cost. They exist because the zero profile belongs to $K_*$. Indeed in the finite models of Section~\ref{models} set $x,y$ and all the averaging variables to zero everywhere, keeping the other computations. The comparisons with zero source use zero forward maps, all readouts vanish and the normalized residuals tend to zero. By Theorem~\ref{sparsethm} the zero profile lifts at $d=1$ in the closed packing cone with $G=0$. Any such point extends with rank $d$ at the isolated vertex by taking the identity there on each approximating packing. Its two coordinates are now $(0,-1)$.

By conic scaling and addition this realizes every point of strictly smaller slope at $x>0$. The equality condition is unchanged. The isolated vertex does not change the graph bounds. Clear denominators and transfer from $\C$ by Lemma~\ref{dense} as in the subspace case.
\end{proof}

\subsection{A converse realization}

For comparison, the full packing cone of any finite graph is itself an integer linear image of an ordinary rank cone. This gives a second route to the subspace assertion, using the additional event input but without the three-axis construction.

\begin{prop}\label{neighbors}
Take one subspace for each vertex of $G$ and one extra subspace. Let $d$ be the rank of the entire list. For the open neighborhood $N(v)$ set
\[
 p_v=r(N(v)\cup\{v\})-r(N(v)).
\]
Then the image of the closed linear rank cone under $(d,(p_v)_v)$ is precisely $\cP_G(K)$ over every field.
\end{prop}
\begin{proof}
For an arrangement, let $B_v$ be the sum of the neighboring spaces. Inside $U_v$ choose a complement to $U_v\cap B_v$. Project in the total sum onto this complement with kernel containing $B_v$. Its rank is $p_v$. The images lie in their corresponding $U_v$, so both ordered edge products vanish. Conversely take the images of a packing as the spaces and the whole ambient space as the extra space. The sum of the neighbor images is in the kernel of the given idempotent at $v$, so the readout is its rank.

To pass to the closures, one inclusion follows by continuity. For the opposite one normalize to $d=1$. All coordinates on the source section are in $[0,1]$ because $d$ includes every space. Thus any convergent sequence of image profiles has a subsequence of lifts converging in the closed section. At $d=0$ all ranks are zero.
\end{proof}

This compactness argument uses the retained dimension. Omitting the dimension before taking the image can lose closedness, as Theorem~\ref{main} illustrates.

\section{Sharpness and consequences}\label{consequences}

\subsection{Exact lift sizes}

The proof gives more information than whether a boundary point is present. Use the forms constructed above before clearing denominators, and define
\[
 \lambda_i=
 \begin{cases}
 1&\text{if there is no negative tick at index }i,\\
 16^{-h_*}&\text{if the last negative tick is }h_*,\\
 0&\text{if the negative ticks are unbounded}.
 \end{cases}
\]
Here the ticks are those of the single fixed printing program. The numerical values depend on that choice.

\begin{prop}\label{liftcost}
At $t=i\in\N$, the maximum of the first coordinate on the normalized section of the source subject to equality with the upper supporting line is
\begin{equation}\label{height}
 b\,\omega_i m_i \lambda_i,\qquad
 b=\tfrac13\ \text{for subspaces},\quad
 b=\tfrac14\ \text{for packings}.
\end{equation}
Normalize subspace arrangements by the dimension of the full sum including the last free subspace, and packings by the common ambient size. If the quantity in \eqref{height} is positive, its reciprocal is the least size of a lift of $(1,1+i^2)$ for these rational forms.
\end{prop}
\begin{proof}
All penalties and the rank subtracted for the vertical ray must vanish at equality. This follows from \eqref{strict}, the strict cost allowance in Lemma~\ref{payment}, and nonnegativity of the last subtraction. In the subspace case a zero last rank means that adding that space does not increase dimension, also on the closed section by subadditivity. A normalized equality point thus reads a vector $b p$ with $p\in K_*$, zero residual sum and support at the single maximizing row if $X^+(p)>0$.

The cap $\bar x_{i,0}\leq m_i$ follows from \eqref{dimD}. Each negative tick gives the further bound \eqref{subsidy}. Hence $X^+(p)\leq\omega_i m_i\lambda_i$. When $\lambda_i>0$ choose $a=\lambda_i$ and growing horizons in Lemma~\ref{slopes}. The common denominator is finite and all the finite models are permitted. Their limit realizes the bound, and the exact normalized lifts have the stated scales. For zero $\lambda_i$ the zero profile realization supplies equality at zero. Scaling a positive maximizing lift gives the reciprocal formula, and any smaller lift would violate maximality on normalization.
\end{proof}

This calculation distinguishes a fixed positive lift from a sequence of points with positive but decreasing first coordinate. For example, if a row misses a single number printed at time $h$ then the maximal available mass drops by a factor $16^h$, even though the image is the same closed wedge as for a complete row at the same parameter. The size of witnesses records information that the mere presence of the ray forgets.

\begin{cor}\label{nogrowth}
There is no total computable bound in $i$ on the size of a least lift of $(1,1+i^2)$ in the cases where it is present for the fixed rational pencil.
\end{cor}
\begin{proof}
If such a bound existed, add one to it and use it instead of the existential choice of $M$ in \eqref{pointtest}. Every coordinate is bounded by the size in these normalized conventions. The resulting $\Pi^0_2$ test would decide $\COF$, contrary to Lemma~\ref{cof} and strictness of the arithmetical hierarchy \cite{Soare}. The same argument works for a computable bound that is not attained by the approximants, since we have included slack.
\end{proof}

\subsection{Fixed points and affine rows}

There is a reason to separate the varying boundary point in Corollary~\ref{complex} from the fixed point used after a quadratic shear. A purely convex observation prevents a stronger version with both quantities fixed.

\begin{thm}\label{affinepoint}
Let $C$ be any convex set in a real vector space, $X,Y,Z$ fixed linear forms and $(a,b)$ a fixed real pair. Then
\[
 \{t\in\R:(a,b)\in (X,Y+tZ)(C)\}
\]
is a union of at most two intervals, allowing empty, unbounded and one-point intervals and any choices of endpoints. In particular its trace on $\N$ is eventually constant. This holds also for the target $(a,b+ct)$ with fixed $c$.
\end{thm}
\begin{proof}
On the fixed slice $C_a=C\cap\{X=a\}$ consider
$f_v(t)=Y(v)-b+t(Z(v)-c)$. If any $v$ gives the identically zero function, every parameter works. If $Z(v)=c$ and $Y(v)\ne b$, this particular point gives no parameter. On each of the two convex sets defined in $C_a$ by $Z(v)>c$ and $Z(v)<c$, the ratio
\[
 t(v)=\frac{b-Y(v)}{Z(v)-c}
\]
ranges over an interval. Indeed on each segment the denominator keeps a fixed strict sign and the ratio is continuous. The union of these two ranges is exactly the requested set in the remaining case.
\end{proof}

Thus fixed-point membership for a fixed first row and a polynomial second row needs degree at least two to represent $\COF$ with one integer parameter. Corollary~\ref{complex} attains this degree. For closedness, degree zero gives a constant question and degree one suffices. The assertion of Theorem~\ref{affinepoint} is nonuniform. It does not provide an algorithm to find the endpoints from arbitrary descriptions of the convex set.

\subsection{Real parameters and ties}

The proof of Theorem~\ref{main} in fact applies to real $t\geq0$. The closure of the image is the wedge with top slope
\[
 1+t^2-\dist(t,\N)^2.
\]
The upper ray is present on the open cell of nearest integer $i$ exactly when $i\in\COF$. At $i+1/2$ it is present when at least one of $i,i+1$ belongs to $\COF$. This last condition is a disjunction because a supporting equality of two summed nonnegative terms cannot be obtained by compensating a strict loss on one row with a gain on another.

For a more general programming interpretation, let $S\subseteq\N$ be any $\sig$ set. Choose a uniform list of enumerable sets $A_i$ with $i\in S$ exactly when $A_i$ is cofinite, by Lemma~\ref{cof}. Replace the program for $(i,n)$ by the program testing $n\in A_i$. No change is needed to the counters or comparisons. This yields an affine family whose closedness pattern on successive nearest-integer cells is $S$. The cone size and forms can depend on the program. If the original fixed cone is retained, one instead precomposes the integer input with a computable reduction to $\COF$. These are distinct uniformity statements.

\subsection{Which graph restriction is essential?}

The subcubic construction admits a simple lower comparison. For maximum degree two the graph is a union of paths, cycles and isolated vertices. We give the complete calculation because it determines whether the degree in Theorem~\ref{main} can be improved for packing cones.

\begin{prop}[The degree threshold]\label{threshold}
For every field and every graph of maximum degree at most two, the packing cone is generated by
\[
 (1,\mathbf1_S),\qquad S\subseteq V(G)\text{ independent}.
\]
This equality holds also for every bipartite graph. All linear images of each such cone are closed.
\end{prop}
\begin{proof}
A packing in dimension one realizes every indicated generator. On the section of size one the normalized ranks $p_v$ satisfy
\[
 0\leq p_v\leq1,\qquad p_v+p_w\leq1\quad(vw\in E(G)).
\]
For a bipartition $A,B$ choose $\theta$ uniformly on $[0,1]$. Include $v\in A$ when $\theta<p_v$ and $v\in B$ when $\theta>1-p_v$. This gives an independent set with the required marginals. Its expected indicator belongs to the finite convex hull.

For degree at most two we need only treat odd cycle components since the other components are bipartite and choices on components can be made independently. Label an odd cycle $0,1,\ldots,2k$. In dimension $d$ the even path from 0 to $2k$ gives
\[
 \rk(P_0-P_{2k})\leq
 \sum_{j=0}^{2k-1}(d-\rk P_j-\rk P_{j+1})
\]
by the edge estimate. The endpoints annihilate in both orders by the last edge. Their difference has rank the sum of their ranks, since it acts invertibly on the direct sum of their images, even in characteristic two. Rearrangement gives the valid inequality $\sum_j p_j\leq k$ on the normalized section.

Take an extreme point of the polytope given by these bounds, edges and sum constraint. If some entry is zero, the support is bipartite. The threshold construction on the support gives integrality by extremality. An entry one forces adjacent zeros. Suppose all entries are strictly between zero and one. All edges cannot be tight since the only solution is all halves, violating the sum bound. With two or more slack edges the number of tight equations, even including the sum, is smaller than the number of variables. A small perturbation in both directions in the common nullspace contradicts extremality. With one slack edge, the others form an even path with alternating values $a,1-a,\ldots,a$. Their sum is $k+a$, again impossible. This proves sufficiency by polyhedral theory \cite{Schrijver}. The cones and their linear images are finitely generated, hence closed.
\end{proof}

Degree three is therefore the smallest maximum degree permitting even a single nonclosed linear image under the inputs of Theorem~\ref{main}. Degeneracy two is also optimal, since graphs of degeneracy at most one are forests. These lower restrictions on graph complexity need no computational hypothesis.

\section{Scope of the reductions}\label{scope}

\subsection{External dependencies}

It is useful to distinguish three statements about multiplication tests.
\begin{enumerate}
\item Failure of exact solvability in every size on negative inputs.
\item Exclusion of sequences of invertible assignments whose normalized rank errors tend to zero, for each fixed negative input.
\item A computable positive tolerance valid simultaneously for all negative inputs.
\end{enumerate}
The second assertion suffices. The first would leave open the sequence of compressed assignments in Proposition~\ref{reject}. The third is a stronger promise than required. A related distinction between exact finite strategies and limiting correlations occurs in Slofstra \cite{Slofstra}. The equations and metrics there are different.

\begin{center}
\small
\begin{tabular}{@{}p{.34\linewidth}p{.59\linewidth}@{}}
\toprule
Conclusion & Principal inputs\\
\midrule
Planar upper bound & Computable dense sequence, proved for the stated sources.\\[3pt]
Table test & Marked-presentation theorem \cite[Proposition 5]{Fu}. The finite link and matrix arguments of \cite{Bachner,Grenfell} are proved above.\\[3pt]
Linear rank lower bound & Table test. Sections~\ref{addresses}--\ref{subspace} supply the program, moments and realization.\\[3pt]
Packing lower bound & Table test and event encoding \cite[Theorem 9.1]{Ganz}. The degree restriction uses linear costs.\\[3pt]
Low-degree closedness & No presentation, event or table input.\\
\bottomrule
\end{tabular}
\end{center}

One could instead use \cite[Proposition 2]{Grenfell}, which invokes the stronger game theorem of \cite[Theorem 1]{Fu}. Even a fixed unspecified sufficient repetition count could be built into an existence proof for a computable family. Such a proof would not specify the count. Our use of Proposition~5 of \cite{Fu} avoids the game and its parallel repetition analysis. The marked-presentation theorem remains an external dependency.

More explicitly, the yes direction of the presentation input uses a
finite algebra with a nonzero marked element $w$. In the realization
in \cite[Section 3.2]{Fu}, the group element $W$ has image
$I+\varphi(w)E_{1,*}$, so a nonzero $\varphi(w)$ indeed gives a
nonidentity element of a finite group. We have not assumed that a
specified irreducible representation sends $W$ to a scalar.
In the converse direction our tuple consists of products of pairs of
unitaries of one common size. Its average squared relator error for
the law of \cite[Proposition 5]{Fu} is bounded by the largest squared
relator error, which tends to zero in that same size sequence. The
normalized trace convention on page 19 of that paper is important
for the lower bound $1/\sqrt{2}$ proved here. Thus no passage from a
game value to a relation on operators, or from an infinite-dimensional
representation to a finite quotient, is being made in this step.
The substantive external implication is precisely the obstruction to
these unitary tuples on nonhalting inputs, proved in that work using
the recovery argument ending on page 42.

\subsection{The order of the two limits}

The limits in Proposition~\ref{onlyif} have positive normalized output. This eliminates all unwanted rows by a nonnegative moment sum. For the selected row a fixed tick can then be tested inside a space of positive limiting proportion. In Lemma~\ref{slopes} the horizon is fixed first and the available proportion can be very small. Compactness supplies an actual point of the normalized section for that horizon. Its size parameter can subsequently tend to zero.

These operations cannot in general be exchanged. Taking $H\to\infty$ with $a=16^{-H}$ directly in \eqref{prescribe} produces vanishing $X^+$, so a limit in the compact section alone yields no nonzero ray. Rescaling before obtaining a zero-cost point risks multiplying residuals by $1/a$. The order used above avoids both difficulties.

\subsection{Where the field enters}

The counters use the distinctness of all nonnegative integer scalars. In prime characteristic the test for coordinate zero also responds to the characteristic itself. The geometric sizes of the cells cannot be inferred by the same proof. The group argument uses complex singular values and polar decomposition. The passage to all fields of characteristic zero occurs only after constructing the full cones.

The subspace realization and degree threshold have no such dependence. The four-corner sign encoding in the graph argument requires division by two. We make no inference from the characteristic-zero lower bound to almost-entropic vectors. Even an inclusion of one source cone in another need not preserve the absence of a single ray.

\section*{Provenance}
\addcontentsline{toc}{section}{Provenance}
OpenAI Codex (GPT-6) developed the mathematical arguments under human direction, consulted the literature, wrote this manuscript and reviewed the proofs. A preliminary account of the two-row construction circulated before this manuscript. The arguments are informal. No independent human verification or formal proof checking is claimed.


\begin{thebibliography}{99}\raggedright
\addcontentsline{toc}{section}{References}
\bibitem{AM} M.~F. Atiyah and I.~G. Macdonald.
\emph{Introduction to Commutative Algebra}. Addison-Wesley, 1969.
\bibitem{Bachner} B. Bachner.
Non-linear-sofic groups exist. Preprint, 2026. \arx{2612.48686v1}.
\bibitem{Chen} R. Chen.
Universal linear images of entropy and rank cones. Preprint, 2026.
\arx{2612.24922v1}.
\bibitem{DFZ} R. Dougherty, C. Freiling and K. Zeger.
Linear rank inequalities on five or more variables. \arx{0910.0284}.
\bibitem{Fu} H. Fu, N. Yu, X. Zhang and T. Zhao.
$\mathrm{LIN\text{-}MIP}^{*}=\mathrm{RE}$. Preprint, 2026.
\arx{2612.47621v1}.
\bibitem{Ganz} D. Ganz.
Real algebraic closure and universality of fractional graph ranks.
Preprint, 2026. \hexref{2612.09426v1}.
\bibitem{Grenfell} M. Grenfell.
A finite graph with a noncomputable fractional Haemers bound.
Preprint, 2026. \hexref{2701.00550v1}.
\bibitem{Herr} C. Herrmann.
Generators for complemented modular lattices and the von-Neumann--J\'onsson coordinatization theorems.
\href{https://www2.mathematik.tu-darmstadt.de/~herrmann/recherche/complementedlattices/coordinatization.pdf}{Author's manuscript}.
\bibitem{Ing} A.~W. Ingleton.
Representation of matroids. In \emph{Combinatorial Mathematics and its Applications}, Academic Press, 1971, pp.~149--167.
\bibitem{KK} R. Koetter and F.~R. Kschischang.
Coding for errors and erasures in random network coding.
\arx{cs/0703061}.
\bibitem{KY} L. K\"uhne and G. Yashfe.
On entropic and almost multilinear representability of matroids.
\arx{2206.03465}.
\bibitem{Li2} C.~T. Li.
The undecidability of conditional affine information inequalities and conditional independence implication with a binary constraint.
\arx{2104.05634}.
\bibitem{Li} C.~T. Li.
Undecidability of network coding, conditional information inequalities, and conditional independence implication.
\arx{2205.11461}.
\bibitem{Pataki} G. Pataki.
On the closedness of the linear image of a closed convex cone.
\emph{Mathematics of Operations Research} 32 (2007), 395--412.
\bibitem{Rock} R.~T. Rockafellar.
\emph{Convex Analysis}. Princeton University Press, 1970.
\bibitem{Rogers} H. Rogers, Jr.
\emph{Theory of Recursive Functions and Effective Computability}.
McGraw-Hill, 1967.
\bibitem{Schrijver} A. Schrijver.
\emph{Combinatorial Optimization. Polyhedra and Efficiency}.
Springer, 2003.
\bibitem{Slofstra} W. Slofstra.
The set of quantum correlations is not closed.
\emph{Forum of Mathematics, Pi} 7 (2019), e1. \arx{1703.08618}.
\bibitem{Soare} R.~I. Soare.
\emph{Recursively Enumerable Sets and Degrees}.
Springer, 1987.
\bibitem{Sun} H. Sun.
Linear rank cones are not polyhedral. \arx{2612.07556}.
\bibitem{vN} J. von Neumann.
\emph{Continuous Geometry}. Princeton University Press, 1960.
\bibitem{Yashfe} G. Yashfe.
On the recognition problem for limits of entropy functions.
\arx{2509.06302}.
\end{thebibliography}
\end{document}